\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,enumitem,microtype}
\usepackage[backref,hidelinks]{hyperref}

\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\Out}{\operatorname{Out}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Cay}{\operatorname{Cay}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\PSL}{\operatorname{PSL}}
\newcommand{\GU}{\operatorname{GU}}
\newcommand{\PSU}{\operatorname{PSU}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\PSp}{\operatorname{PSp}}
\newcommand{\GO}{\operatorname{O}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\POmega}{\operatorname{P\Omega}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\N}{\operatorname{N}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\R}{\mathrm R}
\newcommand{\Lreg}{\mathrm L}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\normal}{\trianglelefteq}
\newcommand{\ve}{\varepsilon}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}[theorem]{Theorem}

\begin{document}

\hypersetup{pdftitle={The CI-property of normal Cayley digraphs over finite simple groups}}
\title[The CI-property of normal Cayley digraphs]{The CI-property of normal Cayley digraphs over finite simple groups}

\author[J.~Xie]{Jin-Hua Xie}
\address{School of Mathematics and Statistics, Hainan Normal University, Haikou, P.~R.~China}
\email{jinhuaxie@hainnu.edu.cn}

\author[Z.~Zhang]{Zhishuo Zhang}
\address{School of Mathematics and Statistics, Hainan University, Haikou, P. R. China}
\email{zhishuozhang@hainanu.edu.cn}

\begin{abstract}
We show that every normal Cayley graph over a finite nonabelian simple group is a CI-graph and classify the finite simple groups for which every normal Cayley digraph is a CI-digraph. For a nonabelian simple group $G$ this directed condition (the NDCI-property) is equivalent to requiring that every union of conjugacy classes be mapped to its inverse by some automorphism of $G$. We also determine when one automorphism works for all such unions. The two classifications differ precisely for $\mathrm{PSL}_n(q)$ with $n\in\{3,5\}$ dividing $q-1$ and $\mathrm{PSU}_n(q)$ with $n\in\{3,5\}$ dividing $q+1$. In these cases the diagonal automorphisms rotate the $n$ regular unipotent classes, and every binary necklace of length $n$ is equivalent to its mirror image.
\end{abstract}



\maketitle

\section{Introduction}\label{sec:introduction}

The Cayley isomorphism problem asks when two isomorphic Cayley
(di)graphs over the same group have connection sets related by a
group automorphism. Its systematic study goes back to a problem of
\'Ad\'am on circulant graphs \cite{Adam1967}. Although \'Ad\'am's
conjecture was disproved by Elspas and Turner \cite{ElspasTurner1970},
it initiated the study of CI-groups and DCI-groups. Babai's
regular-subgroup criterion \cite{Babai1977} provided a group-theoretic
formulation of the CI-property, and the cyclic case was subsequently
completed by Muzychuk \cite{Muzychuk1995,Muzychuk1997}. For general
finite groups the problem remains substantially more difficult; see the
survey of Li \cite{Li2002} and the structural restrictions obtained in
\cite{Li1999,LiLuPalfy2007}. In particular, every finite CI-group is
soluble \cite{Li1999}, and hence no finite nonabelian simple group is a
CI-group.

A Cayley digraph $\Cay(G,S)$ is called normal if the right regular
representation $\R(G)$ is normal in its full automorphism group. The
normalizer of $\R(G)$ in a Cayley automorphism group was determined by
Godsil \cite{Godsil1981}, and normal Cayley digraphs were studied
systematically by Xu \cite{Xu1998}. Normality imposes strong control on
the automorphism group, but it does not by itself imply the
CI-property: Li exhibited normal Cayley digraphs over cyclic $2$-groups
which are not CI-digraphs; see \cite[Example~6.10]{Li2002}. This led to
the study of NDCI-groups and NCI-groups, for which only normal Cayley
digraphs and graphs, respectively, are required to have the
CI-property. These properties have been determined for cyclic groups
\cite{XieFengRyabovLiu2022}, dihedral groups \cite{XieFengZhou2023}
and generalized quaternion groups
\cite{XieFengKwon2022,YangDuFengKwon2026}. For abelian groups,
Ryabov \cite{Ryabov2027} reduced the study of normal CI-digraphs to
abelian $p$-groups.

We consider finite nonabelian simple groups. Although none is a
CI-group, restricting to normal Cayley graphs gives a uniform answer.

\begin{maintheorem}\label{thm:A}
Every finite nonabelian simple group is an NCI-group.
\end{maintheorem}

The directed case is subtler. Using a theorem of Guo, Guo, Ryabov and
Vasil'ev \cite{GuoGuoRyabovVasiliev2023} on central Cayley graphs we show
that $G$ is an NDCI-group if and only if $S^{-1}\in S^{\Aut(G)}$ for
every normal subset $S\subseteq G\setminus\{1\}$. This depends only on
the action of $\Aut(G)$ on the conjugacy classes. Let $\Omega$ be the set
of nonidentity conjugacy classes of $G$, let $A\le\Sym(\Omega)$ be the
group induced by $\Aut(G)$, and let $\iota\colon C\mapsto C^{-1}$. For a
permutation group $A$ on $\Omega$, the \emph{set-orbit closure} $A^\star$
is the largest subgroup of $\Sym(\Omega)$ having the same orbits as $A$
on the power set $2^{\Omega}$.

\begin{maintheorem}\label{thm:B}
A finite nonabelian simple group $G$ is an NDCI-group if and only if
$\iota\in A^\star$.
\end{maintheorem}

Our main result is the complete determination of the finite simple
NDCI-groups.

\begin{maintheorem}\label{thm:C}
A finite nonabelian simple group $G$ is an NDCI-group if and only if $G$
is isomorphic to one of the following groups:
\begin{enumerate}[label=\textup{(\roman*)}]
\item the alternating group $A_n$ with $n\in\{5,6,7,8,10,12,14\}$;
\item the Janko groups $J_1$ and $J_2$;
\item $\PSL_n(q)$ with $(n,q-1)\le2$ or $n\in\{3,5\}$;
\item $\PSU_n(q)$, $n\ge3$, with $(n,q+1)\le2$ or $n\in\{3,5\}$;
\item $\PSp_{2n}(q)$, $n\ge2$;
\item $\Omega_{2n+1}(q)$, $n\ge3$, $q$ odd, with $q\equiv1\pmod4$ or $n=4$;
\item $\POmega^\pm_{2n}(q)$, $n\ge4$, provided that it is real or that
$Z(\Omega^\pm_{2n}(q))=1$;
\item the Steinberg triality groups ${}^3D_4(q)$.
\end{enumerate}
\end{maintheorem}

Here a group is \emph{real} if every element is conjugate to its
inverse. In (vii) $Z(\Omega^\ve_{2n}(q))$ has order two precisely when $q$ is
odd and $4\mid q^n-\ve$, where $\ve$ is the type of the space.
The group $\POmega^\ve_{2n}(q)$ is real precisely when $n=4$ or
when $n$ is even and $(\ve=-\text{ or }q\not\equiv3\pmod4)$ \cite[Theorem~1.2(iv)--(vi)]{TiepZalesski2005}.
The abelian simple groups are cyclic of prime order and hence NDCI
by \cite{XieFengRyabovLiu2022}.

If $G$ has a \emph{class-inverting automorphism}, that is, an
automorphism mapping every element to a conjugate of its inverse, then
$\iota\in A$ and $G$ is NDCI. The converse has just four families of
exceptions.

\begin{maintheorem}\label{thm:D}
A finite nonabelian simple group has a class-inverting automorphism if
and only if it is an NDCI-group and is not isomorphic to $\PSL_3(q)$ with
$3\mid q-1$, $\PSU_3(q)$ with $3\mid q+1$, $\PSL_5(q)$ with $5\mid q-1$,
or $\PSU_5(q)$ with $5\mid q+1$.
\end{maintheorem}

\subsection*{Outline of the proof}
The key distinction is whether the automorphism realizing inversion
can be chosen independently of the set of classes. When $A$ is abelian,
the action on singletons and one transversal of the orbits suffices
to force such a choice
(Section~\ref{sec:criterion}). This applies in particular to the
alternating and sporadic groups (Section~\ref{sec:alt-spor}).

For the linear and unitary groups $G=\PSL^\ve_n(q)$, put $d=(n,q-\ve)$, where $\ve=+$ in the linear case and $\ve=-$ in
the unitary case. When $d\ge3$ we choose
at most two semisimple classes that force any automorphism taking
their set to its inverse to lie in a prescribed coset of the diagonal
group. On the $d$ regular unipotent classes the problem then becomes
whether a reflected necklace can be obtained by rotation. If $n=d$
is prime, these are the only classes moved by the diagonal group.
Every binary necklace on at most five beads has a reflection symmetry,
whereas the subset $\{0,1,3\}$ is chiral on six or more beads.
For composite $n$ a second diagonal orbit imposes an incompatible
rotation (Section~\ref{sec:linear-unitary}).

For orthogonal groups we compute the spinor norms of centralizers and
inverting elements on a common family of odd-dimensional blocks.
For the positive cases in even dimension we enlarge the space by an
irreducible summand and use reality in the larger group
(Sections~\ref{sec:symp-orth-odd} and~\ref{sec:orth-even}).
For most exceptional groups a cyclic quotient of the labels of
rational classes is fixed by automorphisms, while inversion acts
as a reflection (Section~\ref{sec:exceptional}).

We write permutation actions on the right, with
$x^{fg}=(x^f)^g$ and $H^f=f^{-1}Hf$. We use the usual column-vector
convention for matrices. Algebraic groups in Section~\ref{sec:exceptional}
are defined over an algebraic closure of the prime field.

\section{A criterion on conjugacy classes}\label{sec:criterion}

Let $G$ be a group with identity element $1$, and let
$S\subseteq G\setminus\{1\}$. The \emph{Cayley digraph}
$\Gamma=\Cay(G,S)$ has vertex set $G$ and arc set
$\{(g,sg)\mid g\in G,\ s\in S\}$. If $S=S^{-1}$, then $\Gamma$ is viewed
as a Cayley graph. For $g\in G$ define $x^{\R(g)}=xg$ and
$x^{\Lreg(g)}=g^{-1}x$ for all $x\in G$. Then $\R(G)$ and $\Lreg(G)$ are
regular subgroups of $\Sym(G)$ isomorphic to $G$, and
\begin{equation}\label{eq:centralizer-regular}
C_{\Sym(G)}(\R(G))=\Lreg(G).
\end{equation}

A Cayley digraph $\Cay(G,S)$ is \emph{normal} if
$\R(G)\normal\Aut\Cay(G,S)$. It is a \emph{CI-digraph} if, for every
$T\subseteq G\setminus\{1\}$, $\Cay(G,S)\cong\Cay(G,T)$ implies
$T=S^\alpha$ for some $\alpha\in\Aut(G)$. A CI-digraph with $S=S^{-1}$
is called a \emph{CI-graph}. A group $G$ is an \emph{NDCI-group} if every
normal Cayley digraph over $G$ is a CI-digraph, and an \emph{NCI-group}
if every normal Cayley graph over $G$ is a CI-graph.

A subset $S$ is \emph{normal} in $G$ if it is a union of conjugacy
classes. In this case $\Cay(G,S)$ is called \emph{central}.
From now on $G$ is finite, nonabelian and simple. With the notation
of the Introduction we have
\[
 A^\star=\{\pi\in\Sym(\Omega)\mid X^\pi\in X^A
                  \text{ for all }X\subseteq\Omega\}.
\]
Indeed, the right side is the intersection of the setwise stabilizers
of the $A$-orbits on $2^\Omega$. We call a set $X$ with
$X^\iota\notin X^A$ a \emph{witness} to failure of the NDCI-property.

\begin{proof}[Proof of Theorems~\ref{thm:A} and~\ref{thm:B}]
Let $B=\Aut\Gamma$ and let $j$ denote inversion on $G$.
The image of $(x,sx)$ under $\Lreg(g)$ is
$(g^{-1}x,(g^{-1}sg)g^{-1}x)$, so $\Lreg(G)\le B$ exactly when $S$ is normal
in $G$. In that case $(sx)^{-1}=(x^{-1}s^{-1}x)x^{-1}$, so $j$ carries $\Gamma$ to $\Cay(G,S^{-1})$
and interchanges $\R(G)$ and $\Lreg(G)$.

Suppose first that $\Gamma$ is normal. By Babai's criterion
\cite{Babai1977}, $\Gamma$ is a CI-digraph if and only if every
regular subgroup of $B$ isomorphic to $G$ is conjugate in $B$ to
$\R(G)$. Thus failure of CI is equivalent to the existence of a second
regular subgroup $H\cong G$ in $B$. By \cite[Theorem~3.2.1]{Xu2018},
$H$ is normal in $B$ (the proof for graphs uses only normality of
$\R(G)$ and applies equally to digraphs). Thus $H$ centralizes
$\R(G)$, since their intersection is trivial by simplicity.
Consequently $H=\Lreg(G)$ by \eqref{eq:centralizer-regular}.
Conversely $\Lreg(G)$ itself witnesses failure of CI whenever
$S$ is normal in $G$. For an undirected graph this would put
$j$ in $B$, contradicting normality of $\R(G)$. This proves
Theorem~\ref{thm:A}.

Now let $S$ be normal in $G$. If $S^\alpha=S^{-1}$ for
$\alpha\in\Aut(G)$, then $\alpha j\in B$ interchanges the regular
subgroups. Conversely, if $\R(G)$ is not normal in $B$, some
$\varphi\in B$ sends it to $\Lreg(G)$ by
\cite[Theorem~3.1]{GuoGuoRyabovVasiliev2023}, unless $B=\Sym(G)$,
when the digraph is empty or complete and $S=S^{-1}$ already.
Here the theorem on central Cayley graphs includes directed graphs. Composing on the right with a right
translation we may assume $\varphi$ fixes $1$. Then $\varphi j$
fixes $1$ and normalizes $\R(G)$, so belongs to $\Aut(G)$ and
maps $S$ to $S^{-1}$.

We have shown that a normal Cayley digraph fails CI exactly when
it is central, and that a central one is normal exactly when
$S^{-1}\notin S^{\Aut(G)}$. Thus $G$ is NDCI precisely when every normal $S$ satisfies
$S^{-1}\in S^{\Aut(G)}$. Taking unions of nonidentity conjugacy
classes identifies this with $\iota\in A^\star$, proving
Theorem~\ref{thm:B}.
\end{proof}

\begin{corollary}\label{cor:class-inverting}
If $G$ has a class-inverting automorphism, then $G$ is an NDCI-group.
\end{corollary}

\begin{corollary}\label{cor:abelian-out}
Let $G$ be a finite nonabelian simple group. If the permutation group
induced by $\Aut(G)$ on the conjugacy classes is abelian \textup{(}for
instance, if $\Out(G)$ is abelian\textup{)}, then $G$ is an NDCI-group if
and only if $G$ has a class-inverting automorphism.
\end{corollary}

\begin{proof}
Automorphisms commute with inversion, so $\iota$ centralizes $A$.
If $\iota\in A^\star$, singletons show that $\iota$ preserves each
$A$-orbit. Choose a transversal $T$ and $a\in A$ with $T^\iota=T^a$.
Then $\iota$ and $a$ agree on $T$ and, since both commute with $A$,
on all of $\Omega$. Thus $\iota=a\in A$.
The converse follows from Corollary~\ref{cor:class-inverting}.
\end{proof}

\section{Alternating and sporadic groups}\label{sec:alt-spor}

\begin{theorem}\label{thm:alternating}
Let $n\ge5$. The alternating group $A_n$ is an NDCI-group if and only if
$n\in\{5,6,7,8,10,12,14\}$. For these $n$, $A_n$ has a class-inverting
automorphism; it is real \textup{(}all classes are real\textup{)} if and
only if $n\in\{5,6,10,14\}$.
\end{theorem}

\begin{proof}
The group $A_6\cong\PSL_2(9)$ is real, so it is an NDCI-group. Let
$n\ne6$. Then $\Aut(A_n)=S_n$ and $|\Out(A_n)|=2$, so by
Corollary~\ref{cor:abelian-out} $A_n$ is an NDCI-group if and only if it
has a class-inverting automorphism.

We recall the classical facts. Let $x\in A_n$ have cycle type
$\lambda=(\lambda_1,\dots,\lambda_k)$ (a partition of $n$, fixed points
included as parts $1$). The $S_n$-class of $x$ is a single $A_n$-class if
and only if $C_{S_n}(x)\not\le A_n$, that is, if and only if $\lambda$
has an even part or a repeated part; otherwise it splits into two
$A_n$-classes, interchanged by every odd permutation, and
$C_{S_n}(x)=\langle\text{cycles of }x\rangle\le A_n$. In this split
case we can reverse each cycle while fixing one point on it.
This inverts $x$ using $\sum_i(\lambda_i-1)/2=(n-k)/2$ transpositions.
All inverters have the same parity, so $x$ is real in $A_n$ exactly
when $(n-k)/2$ is even. Non-split classes of $A_n$ are $S_n$-classes and therefore real. Consequently inversion $\iota$ fixes
every non-split class and, on each split pair, is either trivial or the
transposition; the outer automorphism $\sigma$ induces the transposition
on every split pair. Thus $\iota\in A=\langle\sigma\rangle$ if and only if
the integers $(n-k)/2$, for $\lambda$ ranging over the partitions of $n$
into distinct odd parts, all have the same parity, that is, all such
partitions have the same number of parts modulo $4$.

If $n\ge9$ is odd, the partitions $(n)$ and $(n-4,3,1)$ have $1$ and $3$
parts. If $n\ge16$ is even, $(n-1,1)$ and $(n-9,5,3,1)$ have $2$ and $4$
parts. If $n\in\{5,7\}$ the only partition of $n$ into distinct odd
parts is $(n)$, and if $n\in\{8,10,12,14\}$ every such partition has
exactly two parts, because four distinct odd parts sum to at least
$16$. This proves the first assertion. For $n\in\{5,10,14\}$ the
relevant parity is even and $A_n$ is real; for $n\in\{7,8,12\}$ it is odd
and $\sigma$ is class-inverting.
\end{proof}

\begin{theorem}\label{thm:sporadic}
Among the $26$ sporadic simple groups exactly $J_1$ and $J_2$ are
NDCI-groups. The Tits group ${}^2F_4(2)'$ is not an NDCI-group.
\end{theorem}

\begin{proof}
For these groups $|\Out(G)|\le2$, so by Corollary~\ref{cor:abelian-out}
$G$ is NDCI if and only if $\iota\in A$, where $|A|\le2$. The groups
$J_1$ and $J_2$ are real. For every other group $G$ the character table
of $G$ and, when $|\Out(G)|=2$, the class fusion from $G$ into $G.2$
\cite{ATLAS,CTblLib} show that $\iota\notin A$; Table~\ref{tab:sporadic}
lists, for each group, a non-real class fixed by $\Aut(G)$, or a real
class moved by the outer automorphism together with a non-real class.
When $|\Out(G)|=2$, the nontrivial outer action interchanges
the two classes in each fusion fibre of size two and fixes
every singleton fibre.
\end{proof}

\begin{table}[htbp]
\caption{Certificates that $\iota\notin A$ for sporadic groups (class
names as in \cite{ATLAS}).}\label{tab:sporadic}
\centering\small
\begin{tabular}{lll}
\toprule
$G$ & $|\Out G|$ & certificate\\
\midrule
$M_{11},M_{23},M_{24},J_4$ & $1$ & non-real class $8a$, $7a$, $7a$, $7a$\\
$Co_1,Co_2,Co_3,Fi_{23}$ & $1$ & non-real class $23a$\\
$Ru,Ly,Th,B,M$ & $1$ & non-real class $16a$, $11a$, $12a$, $23a$, $23a$\\
$M_{22}$ & $2$ & $7a$ non-real, fixed by $\Aut(G)$\\
$McL$ & $2$ & $11a$ non-real, fixed by $\Aut(G)$\\
$Fi_{24}'$ & $2$ & $23a$ non-real, fixed by $\Aut(G)$\\
${}^2F_4(2)'$ & $2$ & $8a$ non-real, fixed by $\Aut(G)$\\
$M_{12}$ & $2$ & $4a$ real, moved; $11a$ non-real\\
$J_3$ & $2$ & $5a$ real, moved; $19a$ non-real\\
$HS$ & $2$ & $8b$ real, moved; $11a$ non-real\\
$He$ & $2$ & $17a$ real, moved; $7a$ non-real\\
$Suz$ & $2$ & $13a$ real, moved; $9a$ non-real\\
$O'N$ & $2$ & $8a$ real, moved; $31a$ non-real\\
$Fi_{22}$ & $2$ & $13a$ real, moved; $11a$ non-real\\
$HN$ & $2$ & $5c$ real, moved; $19a$ non-real\\
\bottomrule
\end{tabular}
\end{table}

\section{Linear and unitary groups}\label{sec:linear-unitary}

\subsection{Notation}
Let $q=p^f$ and $\ve\in\{+,-\}$. If $\ve=+$, put $K=\F_q$,
$\GL^+_n(q)=\GL_n(q)$ and $\mu^+=\F_q^\times$. If $\ve=-$, put
$K=\F_{q^2}$, write $\bar a=a^q$ for $a\in K$ and $\bar x$ for the
entrywise image of a matrix $x$, fix a symmetric matrix
$J\in\GL_n(\F_p)$, let $H(v,w)=v^{T}J\bar w$ be the corresponding
nondegenerate Hermitian form on $K^n$, and put
$\GL^-_n(q)=\GU_n(q)=\{g\in\GL_n(q^2)\mid g^TJ\bar g=J\}$ and
$\mu^-=\{a\in K^\times\mid a^{q+1}=1\}$. In both cases
$\det\GL^\ve_n(q)=\mu^\ve$, a cyclic group of order $q-\ve$. Let
$\SL^\ve_n(q)$ be the kernel of $\det$, let $Z$ be its centre (the
scalar matrices $aI$ with $a\in\mu^\ve$, $a^n=1$), of order
\[
d=(n,q-\ve),
\]
and let $S=\PSL^\ve_n(q)=\SL^\ve_n(q)/Z$; we assume that $S$ is simple,
and that $n\ge3$ if $\ve=-$. For $x\in\SL^\ve_n(q)$ we write $[x]$ for
the $S$-class of $xZ$.

Let $\Omega$ be the set of nonidentity classes of $S$, $A$ the group
induced on $\Omega$ by $\Aut(S)$, and $\iota$ inversion. The group
$\PGL^\ve_n(q)$ acts on $\Omega$ by conjugation, and we write $D$ for the
induced group, the group of \emph{diagonal automorphisms}. Its action
factors through $\PGL^\ve_n(q)/\PSL^\ve_n(q)\cong\mu^\ve/(\mu^\ve)^n\cong
\Z/d\Z$ \textup{(}via the determinant\textup{)}; fix
$h_\delta\in\GL^\ve_n(q)$ with $\det h_\delta$ a generator of $\mu^\ve$
and let $\delta\in D$ be the induced permutation, so $D=\langle\delta
\rangle$. Let $\tau\in\Aut(S)$ be induced by $x\mapsto x^{-T}$ if
$\ve=+$, and by $x\mapsto\bar x$ \textup{(}the $q$-th power Frobenius map,
which preserves $\GU_n(q)$ because $J$ has entries in $\F_p$\textup{)} if
$\ve=-$. Let $\phi$ be induced by the entrywise $p$-th power map. It is
well known that $\Aut(S)$ is generated by $\Inn(S)$, the diagonal
automorphisms, $\phi$ and $\tau$ \cite[Theorem~2.1.4 and
Propositions~2.2.3, 2.3.5]{KleidmanLiebeck1990}. As
permutations of $\Omega$, $D$ is normal in $A$, $\phi$ and $\tau$
commute, $\tau^2=1$, and $\phi^f=1$ if $\ve=+$, while $\tau=\phi^f$ and
$\phi^{2f}=1$ if $\ve=-$. Hence
in both cases
\[
  A=\bigcup_{0\le i<f,\ j\in\{0,1\}}D\phi^i\tau^j .
\]

Let $\Omega_{p'}$ and $\Omega_p$ be the sets of classes of nontrivial
$p'$-elements and of nontrivial $p$-elements of $S$, respectively. They
are disjoint and invariant under $A$ and $\iota$. Since $|Z|=d$ is prime
to $p$, $xZ$ is a $p'$-element if and only if $x$ is semisimple, and
$xZ$ is a $p$-element if and only if $xZ=uZ$ for a unipotent $u$; we call
the classes in $\Omega_{p'}$ and $\Omega_p$ \emph{semisimple} and
\emph{unipotent}, respectively.

\subsection{Conjugacy classes and diagonal orbits}

For $x\in\GL^\ve_n(q)$ let $g(x)$ be the greatest common divisor of the
sizes of all Jordan blocks of $x$ \textup{(}over the algebraic closure of
$K$\textup{)}.

\begin{lemma}\label{lem:centralizer-det}
For $x\in\GL^\ve_n(q)$ we have $\det C_{\GL^\ve_n(q)}(x)=(\mu^\ve)^{g(x)}$.
Consequently, for $x\in\SL^\ve_n(q)$ the $\GL^\ve_n(q)$-class of $x$ is
the union of $e(x):=(g(x),q-\ve)$ classes of $\SL^\ve_n(q)$, which are
permuted regularly by $\GL^\ve_n(q)$ through the quotient
$\mu^\ve/(\mu^\ve)^{g(x)}\cong\Z/e(x)\Z$ of the determinant.
\end{lemma}

\begin{proof}
We use the description of centralizers in terms of elementary divisors
\cite[\S2.5 and \S2.6, Case~(A)]{Wall1963}. Let $\ve=+$. The module $K^n$ is the direct sum of its
$\varpi$-primary components $V_\varpi$, $\varpi$ irreducible of degree
$\ell$, and $C_{\GL_n(q)}(x)=\prod_\varpi C_\varpi$, where $C_\varpi\cong
C_{\GL_{m}(q^{\ell})}(u_{\varpi})$ for a unipotent element $u_\varpi$ whose
Jordan type is the partition $\lambda_\varpi$ formed by the Jordan block
sizes belonging to $\varpi$. The group $C_\varpi$ is a semidirect
product of a unipotent normal subgroup and a subgroup
$\prod_i\GL_{m_i}(q^{\ell})$, where $m_i$ is the multiplicity of the part
$i$ of $\lambda_\varpi$ and the factor $\GL_{m_i}(q^\ell)$ acts on the
$i$ copies of the blocks of size $i$; so the $\F_q$-determinant of an
element $(g_i)_i$ of the latter is $\prod_i\N(\det g_i)^i$, where $\N$ is
the norm from $\F_{q^{\ell}}$ to $\F_q$. As $\N$ is surjective,
$\det C_\varpi=(\F_q^\times)^{\gcd\lambda_\varpi}$, and
$\det C_{\GL_n(q)}(x)=(\F_q^\times)^{g(x)}$.

Let $\ve=-$. The elementary divisors of $x$ are either self-dual,
$\varpi=\varpi^\dagger$ (where $\varpi^\dagger$ has the roots
$\lambda^{-q}$ of $\varpi$), of odd degree $\ell$, or come in pairs
$\{\varpi,\varpi^\dagger\}$ with $\varpi\ne\varpi^\dagger$. A self-dual
$\varpi$ contributes a factor $C_\varpi$ with a subgroup
$\prod_i\GU_{m_i}(q^\ell)$ as above, whose $K$-determinants are
$\prod_i\N(\det g_i)^i$ with $\N$ the norm from $\mu_{q^\ell+1}$ to
$\mu_{q+1}$; this norm is surjective because $\ell$ is odd (it is the
map $a\mapsto a^{E_1E_2}$ with $E_1=(q^\ell+1)/(q+1)$ and
$E_2=(q^\ell-1)/(q-1)\equiv1\pmod{q+1}$). A pair $\{\varpi,
\varpi^\dagger\}$ contributes a factor with a subgroup
$\prod_i\GL_{m_i}(q^{2\ell})$, where $(g_i)_i$ acts on $V_\varpi$ as
before and on $V_{\varpi^\dagger}$ as the inverse of the $H$-adjoint; if
$a=\prod_i\N(\det g_i)^i$ is the $K$-determinant on $V_\varpi$, then the
$K$-determinant on $V_{\varpi^\dagger}$ is $\bar a^{-1}$, and the total
is $a\bar a^{-1}=a^{1-q}$. Since $\N$ is surjective onto $K^\times$ and
$a\mapsto a^{1-q}$ maps $K^\times$ onto $\mu_{q+1}$, we again obtain
$(\mu^-)^{g(x)}$. The second assertion follows because
$\GL^\ve_n(q)/\SL^\ve_n(q)\cong\mu^\ve$ and
$|\mu^\ve:(\mu^\ve)^{g}|=(g,q-\ve)$.
\end{proof}

\begin{lemma}\label{lem:diagonal-orbits}
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $g(x)=1$, in particular if $x$ is semisimple, then $D$ fixes $[x]$.
\item The classes of regular unipotent elements form a $D$-orbit
$\Delta_0$ of length $d$ on which $D$ acts regularly. If $n$ is prime,
$D$ fixes every class outside $\Delta_0$.
\item If $r$ is a prime dividing $d$ with $r<n$, the classes of unipotent
elements of Jordan type $(r,r,\dots,r)$ form a $D$-orbit $\Delta_1$ of
length $r$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $g(x)=1$, the $\GL^\ve_n(q)$-class of $x$ is a single
$\SL^\ve_n(q)$-class by Lemma~\ref{lem:centralizer-det}.

(ii) and (iii). If $u$ is unipotent and $1\ne z\in Z$, then $zu$ is not
unipotent; hence unipotent elements $u,u'$ have $[u]=[u']$ if and only if
they are $\SL^\ve_n(q)$-conjugate. For the regular unipotent elements
$g(u)=n$ and $e(u)=(n,q-\ve)=d$; for the type $(r,\dots,r)$ we have
$g(u)=r$ and $e(u)=(r,q-\ve)=r$. Lemma~\ref{lem:centralizer-det} now
gives (iii) and the first part of (ii). Let $n$ be prime and $x\in
\SL^\ve_n(q)$ with $g(x)>1$. The Jordan block sizes of $x$ over the
algebraic closure add up to $n$ and are all divisible by $g(x)$, so
$g(x)=n$ and $x$ has a single Jordan block, with a single eigenvalue
$\lambda$. Since $x$ is defined over the perfect field $K$, $\lambda\in
K$; then $\lambda\in\mu^\ve$ (for $\ve=-$ because $\lambda^{-q}$ is also
an eigenvalue), $\lambda^n=\det x=1$, and $x=\lambda u$ with $u$ regular
unipotent. Thus $\lambda I\in Z$ and $[x]=[u]\in\Delta_0$. Otherwise
$g(x)=1$ and (i) applies.
\end{proof}

\begin{lemma}\label{lem:t-reflection}
Let $t=\tau\iota\in\Sym(\Omega)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\tau$ normalizes $D$ and $\delta^\tau=\delta^{-1}$.
\item $t$ preserves every $D$-orbit and inverts $D$ by conjugation. If
$\Delta$ is a $D$-orbit of length $m$, identified with $\Z/m\Z$ so that
$\delta$ acts by $x\mapsto x+1$, then $t$ acts on $\Delta$ as a
reflection $x\mapsto c-x$.
\item For every $x\in\SL^\ve_n(q)$ with $g(x)=1$ we have
$[x]^\tau=[x]^{\iota}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $h\in\GL^\ve_n(q)$ induces $c_h$, then $\tau^{-1}c_h\tau$ is induced
by the image of $h$ under the map defining $\tau$, whose determinant is
$\det(h)^{-1}$ if $\ve=+$ and $\overline{\det h}=\det(h)^{q}=\det(h)^{-1}$
if $\ve=-$.

(ii) We have $[x]^t=[y]$ with $y=\tau(x)^{-1}$, that is $y=x^{T}$ if
$\ve=+$ and $y=\bar x^{-1}$ if $\ve=-$. A matrix is similar to its
transpose, and two elements of $\GU_n(q)$ are conjugate in $\GU_n(q)$ if
and only if they have the same elementary divisors
\cite[\S2.6, Case~(A)(ii)]{Wall1963};
since $\bar x^{-1}$ has the same elementary divisors as $x$ (they are
invariant under $\varpi\mapsto\varpi^\dagger$), in both cases $y$ is
$\GL^\ve_n(q)$-conjugate to $x$, so $[x]$ and $[x]^t$ lie in the same
$D$-orbit. As $\iota$ centralizes $D$, (i) gives $t^{-1}\delta
t=\delta^{-1}$. Fix $\omega_0\in\Delta$ and identify
$\omega_0^{\delta^k}$ with $k\in\Z/m\Z$; if $\omega_0^t=\omega_0^{\delta^c}$,
then $(\omega_0^{\delta^k})^t=(\omega_0^t)^{\delta^{-k}}=
\omega_0^{\delta^{c-k}}$, so $t$ acts as $k\mapsto c-k$.

(iii) By (ii), $[x]^t$ lies in the $D$-orbit of $[x]$, which is $\{[x]\}$
by Lemma~\ref{lem:diagonal-orbits}(i). Hence $[x]^\tau=[x]^{\iota}$.
\end{proof}

\subsection{The case \texorpdfstring{$d\le2$}{d<=2}}

\begin{proposition}\label{prop:d-le-2}
If $d\le2$, then $\tau$ or $\tau\delta$ is class-inverting. In
particular $S$ is an NDCI-group. More precisely, if $d=2$ and $\ve=+$,
then $\tau$ is class-inverting if and only if $q\equiv1\pmod4$ or
$4\mid n$. If $d=2$ and $\ve=-$, then $\tau$ is class-inverting
if and only if $\det J\equiv(-1)^{n/2}$ modulo squares in $\F_q^\times$,
in particular when $J$ is antidiagonal.
\end{proposition}

\begin{proof}
If $d=1$, Lemma~\ref{lem:t-reflection} gives $t=1$, so $\tau$ induces $\iota$.
Suppose $d=2$, so $n$ is even and $q$ odd. Write $V=K^n$.
By Lemma~\ref{lem:t-reflection}, $t$ preserves each $D$-orbit. Only $D$-orbits of length two matter. For such an
orbit containing $[x]$, the $\GL^\ve_n(q)$-class of $x$ splits
into at most $d=2$ classes of $\SL^\ve_n(q)$ by
Lemma~\ref{lem:centralizer-det}, since $g(x)\mid n$. Both classes
must occur and remain distinct after projection. Thus $g(x)$ is
even and $\det C_{\GL^\ve_n(q)}(x)=(\mu^\ve)^2$.
It follows that $t$ fixes $[x]$ precisely when a conjugator from $x$ to
$\tau(x)^{-1}$ in $\GL^\ve_n(q)$ has square determinant in $\mu^\ve$.

Write $x=su$ for its Jordan decomposition, put $N=u-1$, and set
\[
  L=\sum_{i\ge1}(\ker N^i\cap\operatorname{im}N^i).
\]
The block sizes of $u$ are those of $x$ over the algebraic closure,
so all are even. On a block of size $2a$ the indicated sum is the
image of $N^a$, whence $\dim L=n/2$.
Whenever $(\operatorname{im}N^i)^\perp=\ker N^i$ for all $i$,
the space $L$ is totally isotropic. Indeed, for $i\le j$ the $j$th
summand is contained in $\operatorname{im}N^i$ and the $i$th
in $\ker N^i$.

In the linear case choose an invertible symmetric $P$ with
$PxP^{-1}=x^T$ \cite[Theorem~1]{TausskyZassenhaus1959}.
Relative to $P$, both $x$ and $N$ are self-adjoint, since $u$
is a polynomial in $x$. Hence $L$ is totally isotropic and $P$
is hyperbolic, giving $\det P\equiv(-1)^{n/2}$ modulo squares.

In the unitary case $N^*=u^{-1}-1=-u^{-1}N$, so the same
orthogonality holds for $H$. By \cite[Theorem~A]{RocheVinroot2018}
there is an antiunitary involution $\kappa$ inverting $x$, i.e.\
a semilinear involution satisfying
$H(\kappa v,\kappa w)=\overline{H(v,w)}$ and
$\kappa x\kappa=x^{-1}$.
It inverts $u$ by uniqueness of the Jordan decomposition and
preserves $L$ since $u^{-1}-1=-u^{-1}N$ has the same kernels and
images of powers as $N$. By Galois descent
$V^\kappa$ is an $\F_q$-form of $V$ and $\dim_{\F_q} L^\kappa=n/2$.
The restriction of $H$ to $V^\kappa$ is symmetric and nondegenerate
and contains the totally isotropic subspace $L^\kappa$, so it is hyperbolic. Let $B$ have as columns an
$\F_q$-basis of $V^\kappa$, and let $\kappa_0$ be entrywise
$q$-Frobenius. Then $\kappa=B\kappa_0B^{-1}$ and
$w=\kappa_0\kappa\in\GU_n(q)$ conjugates $x$ to $\tau(x)^{-1}$.
Taking determinants in $w=\bar B B^{-1}$ and in the Gram matrix
$B^TJ\bar B$ of the fixed space gives
\[
 \det w=(\det B)^{q-1},\qquad
 \det J\,\N_{K/\F_q}(\det B)\equiv(-1)^{n/2}
                    \pmod{(\F_q^\times)^2}.
\]
Writing $\det B$ as a power of a generator of $K^\times$ shows
that $\det w$ is a square in $\mu^-$ exactly when
$\N_{K/\F_q}(\det B)$ is a square in $\F_q^\times$.

Thus the square class is independent of $x$, and $t$ is either
$1$ or $\delta$. Hence $\iota=\tau t$ is induced by an automorphism.
Since the regular unipotent orbit has length two, $\tau$ itself
induces $\iota$ exactly when the determinant above is a square.
\end{proof}

\subsection{Semisimple classes with small stabilizer}

\begin{lemma}\label{lem:X0}
Suppose $d\ge3$. There is a set $X_0\subseteq\Omega_{p'}$ of at most
two classes with $\Stab_A(X_0)=D$. For this set we have
\[
 W(X_0):=\{a\in A\mid X_0^a=X_0^\iota\}=\tau D.
\]
\end{lemma}

\begin{proof}
Modulo $D$ we need only consider $\phi^i\tau^j$
with $0\le i<f$, $0\le j\le1$, also in the unitary case since
$\tau=\phi^f$ there. Put $a=\ve q$ and
\[
 r=(q^2+\ve q+1)/(3,q-\ve).
\]
First suppose $(\ve,q)\ne(-,2)$. Then $r>3$ and $(r,q-\ve)=1$.
Indeed, the common divisor before division is $(3,q-\ve)$, and
if it is three the numerator is divisible by three only once.
Choose $\lambda$ of order $r$ and take the semisimple element
with eigenvalues $\lambda,\lambda^a,\lambda^{a^2}$ and $n-3$
ones. The determinant is one since $r\mid 1+a+a^2$. The order
of $a$ modulo $r$ is three, as $a^3\equiv1$ and $(r,a-1)=1$.
In the linear case use multiplication
on $\F_{q^3}$. In the unitary case use multiplication on
$\F_{q^6}$ with form $\Tr_{\F_{q^6}/\F_{q^2}}(v w^{q^3})$.
Here $\lambda^{q^3+1}=1$ and $\langle -q\rangle=\langle q^2\rangle$
modulo $r$.

Since $(r,|Z|)=1$, no nonidentity central multiple of this element
has order $r$. Thus by
Lemma~\ref{lem:centralizer-det} and elementary divisors, the class
is fixed precisely when
\[
 (-1)^j p^i\in\langle a\rangle=\{1,a,-1-a\}\pmod r .
\]
Here $\tau$ in the unitary case acts as inversion on eigenvalue
multisets since they are stable under the power $-q$.
For $\ve=+$ and $q\ge5$ we have $r>q+1+q/p$.
For $\ve=-$ and $q\ge3$ we have $r>q+q/p$
(check $q=3,4,5$ directly, and use $r\ge(q^2-q+1)/3$ for $q\ge7$).
In these ranges $p^i\le q/p<q-1$, and the absolute difference
between $(-1)^jp^i$ and each listed residue is less than $r$.
Thus only equality with $1$ is possible, giving $(i,j)=(0,0)$.

For $(\ve,q)=(+,4)$ the order-seven class leaves only $1,\phi$ modulo $D$.
Adjoin the class with eigenvalues $\xi,\xi^{-1},1,\ldots,1$
for $|\xi|=5$, which $\phi$ moves. The orders distinguish the classes.
For $(\ve,q)=(-,2)$ we have $3\mid n$, and simplicity excludes $n=3$.
Use the same unitary construction on $\F_{2^{10}}$ in dimension
five with $r=11$, extending by the identity. Here $11\mid 2^5+1$
and $11\mid\sum_{i=0}^{4}(-2)^i$, giving determinant one.
Then $\langle-2\rangle$ has order five modulo $11$ and does not contain
$-1$, excluding $\tau$.
Taking $X_0$ to consist of the class or classes just constructed
gives $\Stab_A(X_0)=D$. By Lemma~\ref{lem:t-reflection}(iii)
we have $X_0^\tau=X_0^\iota$, whence
$W(X_0)=\tau D$.
\end{proof}

\subsection{The classification}

\begin{theorem}\label{thm:linear-unitary}
Let $S=\PSL^\ve_n(q)$ be simple, with $n\ge3$ if $\ve=-$, and let
$d=(n,q-\ve)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $S$ is an NDCI-group if and only if $d\le2$ or $n\in\{3,5\}$.
\item $S$ has a class-inverting automorphism if and only if $d\le2$.
\end{enumerate}
\end{theorem}

\begin{proof}
If $d\le2$, then $S$ has a class-inverting automorphism by
Proposition~\ref{prop:d-le-2}.

Suppose $d\ge3$, put $t=\tau\iota$ and choose $X_0$ as in
Lemma~\ref{lem:X0}. For any set $Y$ of unipotent
classes, an element of $A$ carrying $X_0\cup Y$ to its inverse must
carry $X_0$ to its inverse, since element orders distinguish the two
parts. By Lemma~\ref{lem:X0} it lies in $\tau D$. Consequently
\[
 (X_0\cup Y)^\iota\in (X_0\cup Y)^A
 \quad\Longleftrightarrow\quad Y^t\in Y^D,
\]
since $\iota$ commutes with $A$ and $\tau$ normalizes $D$.
By Lemmas~\ref{lem:diagonal-orbits} and~\ref{lem:t-reflection},
$t$ acts by a reflection on each $D$-orbit in cyclic coordinates.
If $\iota\in A$ then $\iota\in W(X_0)=\tau D$, so $t\in D$.
This is impossible since $t$ inverts the rotation of order $d\ge3$
on the regular unipotent orbit $\Delta_0$.

If $n$ is prime, then $d=n$ and both $t$ and $D$ fix the complement
of $\Delta_0$ pointwise. For $d\le5$ every subset of $\Delta_0$
has a reflection symmetry, since the smaller of the subset and its
complement has at most two points. A singleton $\{z\}$ is fixed by
$x\mapsto 2z-x$ and a pair $\{z,w\}$ by $x\mapsto z+w-x$.
Any two reflections differ by a rotation.
Thus $X^t\in X^D$ for every $X\subseteq\Omega$, giving $\iota\in A^\star$.
For $d\ge6$ the cyclic gaps $1,2,d-3$ of $\{0,1,3\}$ are distinct,
so reversal cannot be a cyclic shift. Taking these three points
as $Y$ gives $Y^t\notin Y^D$.

If $n$ is composite, let $r$ be a prime divisor of $d$ and choose
$y\in\Delta_1$ as in Lemma~\ref{lem:diagonal-orbits}(iii).
For $Y=\{y\}\cup Y_0$, the equality $Y^t=Y^{\delta^j}$ fixes $j$
modulo $r$ through $y$. On $\Delta_0$ write $t(z)=c-z$.
Taking $Y_0=\{0\}$ forces $j=c$ modulo $d$, whereas $Y_0=\{0,1\}$
forces $j=c-1$ modulo $d$, since $d\ge3$. These requirements differ
modulo $r$, so at least one choice fails. This completes both claims.
\end{proof}

In particular, all failures in this family have witnesses of size at
most five. For example, in $\PSL_7(8)$ the three unipotent classes
at positions $0,1,3$ together with the semisimple class constructed
in Lemma~\ref{lem:X0} give a witness of size four.

\section{Symplectic and odd-dimensional orthogonal groups}\label{sec:symp-orth-odd}

\subsection{Symplectic groups}

\begin{theorem}\label{thm:symplectic}
Let $n\ge2$ and let $G=\PSp_{2n}(q)$ be simple. Then $G$ is an
NDCI-group. More precisely:
\begin{enumerate}[label=\textup{(\alph*)}]
\item if $q$ is even or $q\equiv1\pmod4$, then $G$ is real;
\item if $q\equiv3\pmod4$, then $G$ is not real, and the diagonal
automorphism $\delta$ \textup{(}conjugation by a symplectic similitude of
non-square multiplier\textup{)} is class-inverting.
\end{enumerate}
\end{theorem}

\begin{proof}
The assertion about reality follows from
\cite[Theorem~1.2(i)]{TiepZalesski2005}. Suppose $q\equiv3\pmod4$.
By Wonenburger's factorization \cite{Wonenburger1966}
(also \cite[Theorem~A]{RocheVinroot2018}), each $x\in\Sp_{2n}(q)$
is inverted by a symplectic similitude of multiplier $-1$.
All such similitudes belong to the same coset of $\Sp_{2n}(q)$.
Any similitude of nonsquare multiplier can be scaled to have
multiplier $-1$ without changing conjugation. Thus $\delta$ induces
inversion on classes of the projective quotient.
\end{proof}

\subsection{An orthogonal block calculation}
We work simultaneously in odd and even dimensions, using $\GO(V)$
for the full isometry group. Let $q=p^f$ be odd, write
$\F=\F_q$ and $\square=\F^{\times2}$, and choose a nonsquare
$\nu\in\F^\times$. Let $V$ be a nondegenerate quadratic space with
quadratic form $Q$ and polar form $\beta(u,v)=Q(u+v)-Q(u)-Q(v)$, and for
a nondegenerate subspace $W$ let $\disc W\in\F^\times/\square$ be the
product of the values of $Q$ on an orthogonal basis. Let
$\theta\colon\GO(V)\to\F^\times/\square$ be the spinor norm
($\theta(r_v)=Q(v)\square$ for the reflection $r_v$), and
\[
\Lambda=\{\pm1\}\times\F^\times/\square,\qquad
\ell=(\det,\theta)\colon\GO(V)\to\Lambda .
\]
Here $\ell$ is multiplicative on orthogonal sums and has kernel
$\Omega(V)$. In particular elements of odd order lie in this kernel.
For $D\in\GO(V)$ with $D^2=1$, an orthogonal basis of its $(-1)$-eigenspace
$E_-$ expresses $D$ as a product of reflections, so
$\ell(D)=((-1)^{\dim E_-},\disc E_-)$. Write $\rho_c=(-1,c)$,
using square classes in the second coordinate.

For $x\in\Omega(V)$ let $L(x)=\ell(C_{\GO(V)}(x))$ and let
$I(x)$ be the image under $\ell$ of the set of isometries inverting
$x$. Given any such isometry $h$, we have $I(x)=\ell(h)L(x)$.
In particular $x$ is real in $\Omega(V)$ precisely when $1\in I(x)$.

For odd $i=2k+1$ and $c\in\F^\times$ let $W_i(c)$ have basis
$e_0,\dots,e_{2k}$ with $\beta(e_a,e_b)=(-1)^b\,2c$ if $a+b=2k$ and
$\beta(e_a,e_b)=0$ otherwise, let
$X$ be the nilpotent map $e_a\mapsto e_{a+1}$ ($e_{2k+1}=0$), and let
$u_i=(1+X)(1-X)^{-1}$. One checks directly that $\beta$ is symmetric and
nondegenerate with $\disc W_i(c)=c$, that $X$ is skew, and hence that
$u_i\in\GO(W_i(c))$ is unipotent with a single Jordan block of size $i$.
For $\varepsilon=\pm1$ we write $\varepsilon J_i$ for $\varepsilon u_i$
acting on $W_i(c)$; whenever several blocks $J_i$ occur together, they
are taken on spaces $W_i(c)$ with one and the same $c$.

\begin{lemma}\label{lem:odd-block}
The map $D\colon X^ae_0\mapsto(-1)^aX^ae_0$ satisfies $D^2=1$ and lies in
$\GO(W_i(c))$. It satisfies $DXD^{-1}=-X$, so it inverts $u_i$ and $-u_i$, and
\[
\ell(D)=\ell(-1_{W_i(c)})^{k}\cdot\bigl(1,(-1)^{k(k+1)/2}\bigr),
\qquad (-1)^{k(k+1)/2}=\Bigl(\frac{2}{2k+1}\Bigr),
\]
where $\bigl(\frac2i\bigr)$ is the Jacobi symbol.
\end{lemma}

\begin{proof}
$DXD^{-1}=-X$ is clear, and $D$ preserves $\beta$ because
$\beta(X^ae_0,X^be_0)\ne0$ forces $a+b$ even. By the Cayley transform,
$Du_iD^{-1}=(1-X)(1+X)^{-1}=u_i^{-1}$. The $(-1)$-eigenspace $E_-$ is
spanned by the $k$ vectors $X^ae_0$, $a$ odd; its Gram matrix has
entries $(-1)^b\beta(e_{a+b},e_0)$, which vanish for $a+b>2k$ and equal
$-2c$ for $a+b=2k$. Reversing the order of the columns, its determinant
is $(-1)^{k(k-1)/2}(-2c)^k$, so $\disc E_-=(-1)^{k(k+1)/2}c^k$ and
we get $\ell(D)=((-1)^k,(-1)^{k(k+1)/2}c^k)=
\ell(-1_{W_i(c)})^k(1,(-1)^{k(k+1)/2})$. Finally
$(2/(2k+1))=(-1)^{((2k+1)^2-1)/8}=(-1)^{k(k+1)/2}$.
\end{proof}

\begin{lemma}\label{lem:unipotent-detect}
Let $N$ be a nilpotent endomorphism of a finite-dimensional vector space
$U$, and for $i\ge1$ let $M_i(N)=\ker N^i/(\ker N^{i-1}+N\ker N^{i+1})$,
whose dimension is the number of Jordan blocks of size $i$. If
$g\in\GL(U)$ commutes with $N$ and induces the identity on every
$M_i(N)$, then $g$ is unipotent.
\end{lemma}

\begin{proof}
The spaces $M_i$ are additive over $N$-stable direct sums. Over the
algebraic closure, decompose $U=U_\lambda\oplus U'$ into a generalized
eigenspace of $g$ and a complement, both $N$-stable; if $i$ is the size
of a Jordan block of $N|_{U_\lambda}$, then $g$ acts on $M_i(U_\lambda)
\ne0$ with the single eigenvalue $\lambda$, so $\lambda=1$.
\end{proof}

\begin{proposition}\label{prop:explicit-split}
Let $V=\perp_{j=1}^r W_{i_j}(c)$ and
$x=\bigoplus_{j=1}^r\varepsilon_jJ_{i_j}$, where $i_j=2k_j+1$,
$\varepsilon_j\in\{\pm1\}$ and the pairs $(i_j,\varepsilon_j)$
are distinct. Suppose that an even number of signs are negative.
Then $x\in\Omega(V)$ and
\[
 L(x)=\langle\rho_c\rangle,\qquad I(x)=(1,\eta)L(x),\qquad
 \eta=\prod_{j=1}^r\Bigl(\frac2{i_j}\Bigr).
\]
In particular $x$ is real in $\Omega(V)$ if and only if
$q\equiv1\pmod4$ or $\eta=1$.
\end{proposition}

\begin{proof}
Each $J_{i_j}$ has odd order and each $-1_{W_{i_j}(c)}$ has
image $\rho_c$, so $\ell(x)=1$.
Let $g\in C_{\GO(V)}(x)$. Then $g$ preserves the
generalized eigenspaces $V_\pm=\perp_{\varepsilon_j=\pm1}W_{i_j}(c)$ and
commutes with the Cayley transforms $X_\pm$ of $\pm x|_{V_\pm}$. If $i$
occurs in $V_\varepsilon$ (exactly once, as $W_{i_j}$), then
$M_i(X_\varepsilon)$ is $1$-dimensional, spanned by the image of $e_0$,
and the symmetric form $(a,b)\mapsto\beta(a,X_\varepsilon^{i-1}b)$ induces
a nonzero $g$-invariant form on it. Indeed, skew-adjointness makes
$\ker X_\varepsilon^{i-1}+X_\varepsilon\ker X_\varepsilon^{i+1}$
orthogonal to $\ker X_\varepsilon^i$ for this form, and its value
on the generator is $2c$. Thus $g$ acts on it by a sign
$c_j(g)=\pm1$. Put $s=\bigoplus_jc_j(g)1_{W_{i_j}}\in C_{\GO(V)}(x)$.
Then $gs^{-1}$ commutes with $X_\pm$ and acts trivially on all
$M_i(X_\pm)$, so it is unipotent by Lemma~\ref{lem:unipotent-detect} and
$\ell(g)=\ell(s)\in\langle\rho_c\rangle$. Negating just one
summand realizes $\rho_c$, proving equality.

The direct sum $h$ of the inverters in Lemma~\ref{lem:odd-block}
has $\ell(h)=\rho_c^{\sum_j k_j}(1,\eta)$. This gives the stated
coset, which contains $1$ exactly when $\eta\in\square$.
\end{proof}

\subsection{Odd-dimensional orthogonal groups}

\begin{theorem}\label{thm:orth-odd}
Let $q$ be odd and $n\ge3$. Then $\Omega_{2n+1}(q)$ is an NDCI-group if
and only if $q\equiv1\pmod4$ or $n=4$. Moreover, $\Omega_{2n+1}(q)$ has
a class-inverting automorphism exactly in these cases, and it is real in
these cases.
\end{theorem}

\begin{proof}
If $q\equiv1\pmod4$, then $\Omega_{2n+1}(q)$ is real, and so is
$\Omega_9(q)$ for $q\equiv3\pmod4$, by the theorem of Tiep and Zalesski
\cite[Theorem~1.2(ii),(iii)]{TiepZalesski2005}. In both cases the
identity is class-inverting.

Now let $q\equiv3\pmod4$ and $n\ne4$. Then $f$ is odd and
$\Out(G)\cong\Z/2\times\Z/f$ for $G=\Omega_{2n+1}(q)$, with the
first factor induced by $\SO(V)\setminus\Omega(V)$
\cite[Theorem~2.1.4 and Proposition~2.6.3]{KleidmanLiebeck1990}.
By Corollary~\ref{cor:abelian-out}, if $G$ is NDCI, $\iota$ must be
the identity or the permutation induced by the nontrivial diagonal
automorphism, since the field factor has odd order. The latter
automorphism moves the class of
every $x$ in Proposition~\ref{prop:explicit-split}, as
$(1,\nu)\notin L(x)$. It suffices to find two such elements of
opposite reality.

Put $a=2n+1$ and take $c$ representing $\disc V$. Since the number
of blocks is odd, each of the following decompositions has the
required discriminant. Let $b=1$ for odd $n$ and $b=3$ for even $n$.
\[
x_1=J_a,\qquad x_2=J_b\oplus-(J_b\oplus J_{a-2b}).
\]
Both satisfy the hypotheses of Proposition~\ref{prop:explicit-split}
($a-2b\ne b$ because $a\ne3b$), with signs $(2/a)$ and
$(2/b)^2(2/(a-2b))=(2/(a-2b))$. If $n$ is odd, then $a\equiv3\pmod4$ and
$\{a,a-2\}\equiv\{3,1\}$ or $\{7,5\}\pmod8$; if $n$ is even, then
$a\equiv1\pmod4$ and $\{a,a-6\}\equiv\{1,3\}$ or $\{5,7\}\pmod8$. In all
cases $(2/a)\ne(2/(a-2b))$. Hence exactly one of $x_1,x_2$ is real.
The non-real class rules out the identity and the real class rules
out the diagonal automorphism, proving the assertion.
\end{proof}

\section{Even-dimensional orthogonal groups}\label{sec:orth-even}

Let $n\ge4$, $\ve=\pm$, and $S=\POmega^\ve_{2n}(q)=\Omega/Z$, where
$\Omega=\Omega^\ve_{2n}(q)$ and $Z=Z(\Omega)$. For $q$ odd, $|Z|=2$ if
$4\mid q^n-\ve$ and $Z=1$ otherwise; for $q$ even, $Z=1$. Recall
\cite[Theorem~1.2(iv)--(vi)]{TiepZalesski2005},
\cite[Theorem~3]{VdovinGalt2010} that $S$ is real exactly when
$n=4$ or when $n$ is even and $(\ve=-\text{ or }q\not\equiv3\pmod4)$.
Let $V$ denote the underlying quadratic space.

\begin{theorem}\label{thm:orth-even}
Let $n\ge4$ and $S=\POmega^\ve_{2n}(q)$. Then $S$ is an NDCI-group if and
only if $S$ is real or $Z(\Omega^\ve_{2n}(q))=1$. Equivalently, $S$ is not
an NDCI-group exactly when $q$ is odd and
\begin{enumerate}[label=\textup{(N\arabic*)}]
\item $n$ is odd, $\ve=+$ and $q\equiv1\pmod4$; or
\item $n$ is odd, $\ve=-$ and $q\equiv3\pmod4$; or
\item $n\ge6$ is even, $\ve=+$ and $q\equiv3\pmod4$.
\end{enumerate}
If $S$ is NDCI but not real, then $n$ is odd and conjugation by any
element of $\GO^\ve_{2n}(q)\setminus\SO^\ve_{2n}(q)$ \textup{(}$q$
odd\textup{)}, respectively of $\GO^\ve_{2n}(q)\setminus\Omega^\ve_{2n}(q)$
\textup{(}$q$ even\textup{)}, is class-inverting.
\end{theorem}

\subsection{The NDCI cases}

\begin{proposition}\label{prop:orth-even-ci}
Let $n$ be odd.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $q$ is odd and $Z(\Omega^\ve_{2n}(q))=1$, then conjugation by
any $r\in\GO(V)\setminus\SO(V)$ is class-inverting on $S$.
\item If $q$ is even, then conjugation by any $t\in\GO(V)\setminus
\Omega(V)$ is class-inverting on $S$.
\end{enumerate}
\end{proposition}

\begin{proof}
We enlarge $V$ by a summand carrying an isometry whose inverters
all have nontrivial component.
Write $\partial$ for the component map of an orthogonal group,
with values in $\Z/2$. It is given by $(-1)^{\partial(g)}=\det g$
in odd characteristic and by the Dickson invariant in characteristic
two, where $\partial(g)=\operatorname{rank}(g-1)\bmod 2$. It is additive on orthogonal sums.

Choose an odd $m>2n$ and a prime $r$ with
$\operatorname{ord}_r(q)=2m$ \cite{Zsigmondy1892}.
On $W=\F_{q^{2m}}$ take
$Q_W(v)=\Tr_{\F_{q^m}/\F_q}(v^{q^m+1})$.
Its polar form is the nondegenerate trace pairing
$(v,w)\mapsto\Tr_{\F_{q^{2m}}/\F_q}(v w^{q^m})$.
The space has minus type since the norm fibres give
$1+(q^{m-1}-1)(q^m+1)=q^{2m-1}-(q-1)q^{m-1}$ zeros.
Multiplication by an element of order $r$ gives an irreducible
isometry $y$, since $r\mid q^m+1$ and $\operatorname{ord}_r(q)=2m$.
Its odd order gives $y\in\Omega(W)$.
The map $b:v\mapsto v^{q^m}$ inverts $y$ and has $\partial(b)=1$,
as $\dim\ker(b-1)=m$ is odd. Every isometric inverter of $y$
has this same component. Indeed, its quotient by $b$ centralizes
the irreducible $y$ and is therefore a scalar over $\F_{q^{2m}}$.
Preservation of the trace pairing forces its norm to $\F_{q^m}$ to be one. Such scalars have
determinant one in odd characteristic and odd order in characteristic two.

Now $4\mid\dim(V\perp W)$. If $q\equiv3\pmod4$, the hypothesis
$Z(\Omega(V))=1$ forces $V$ to have plus type, so $V\perp W$
has minus type. Thus in all cases $\Omega(V\perp W)$ is real
\cite[Lemma~5.4 and Theorems~5.5--5.6]{TiepZalesski2005}.
For $x\in\Omega(V)$ we have $x\oplus y\in\Omega(V\perp W)$ by
multiplicativity of determinant and spinor norm, or additivity of
the Dickson invariant. Choose an inverter in this larger group.
It preserves $W$ and $V$, since the eigenvalues of $y$ and $y^{-1}$
have degree $2m>2n$. Its restriction $h$ to $V$ therefore inverts $x$
and has $\partial(h)=1$.

For even $q$, all such $h$ lie in the same coset of $\Omega(V)$.
For odd $q$, $-1_V\in\SO(V)\setminus\Omega(V)$, so replacing $h$
by $-h$ if necessary puts it in any prescribed determinant-minus-one
coset modulo $\Omega(V)$. Hence for any fixed representative in the
statement and every $x$, an inverter of $x$ lies in its coset.
This proves the claim.
\end{proof}

\subsection{The non-NDCI cases}\label{subsec:orth-even-fail}

\begin{lemma}[rigid real sets]\label{lem:rigid-real}
Let $G$ be a finite nonabelian simple group, $R$ a set of real classes
and $C$ a non-real class. If no element of $\Stab_A(R)$ maps $C$ to
$C^{-1}$, then $G$ is not an NDCI-group.
\end{lemma}

\begin{proof}
Let $X=R\cup\{C\}$. The set of real classes is invariant under $A$ and
fixed pointwise by $\iota$, so $X^a=X^\iota$ forces $R^a=R$ and
$C^a=C^{-1}$. Thus $X$ is a witness by Theorem~\ref{thm:B}.
\end{proof}

In (N1)--(N3) we have $n\ge5$, $q=p^f$ odd and $-1_V\in\Omega(V)$,
so $\disc V=\theta(-1_V)=1$ modulo squares. Use the notation of
Section~\ref{sec:symp-orth-odd} and write $[x]$ for the class of
$xZ$ in $S$. All automorphisms are induced by a power of the field
automorphism $\phi$ followed by conjugation by a similitude
$g\in\mathrm{CO}(V)$ \cite[Theorem~2.1.4, (2.7.3) and (2.8.5)]{KleidmanLiebeck1990}.
We use an $\F_p$-form of $V$, available since the space is split
or $f$ is odd. If $g$ has multiplier $\mu(g)$ and $k\in\GO(V)$ is
a product of $e$ reflections, conjugation carries each reflecting
vector to its image under $g$, giving
\[
 \ell(gkg^{-1})=(\det k,\mu(g)^e\theta(k))=:g_*\ell(k).
\]
In particular a nonsquare multiplier interchanges $\rho_1$ and
$\rho_\nu$, and $L(gyg^{-1})=g_*L(y)$.

\emph{Key observation.} Let $y\in\Omega(V)$ with
$L(y)=\langle\rho_c\rangle$, and let $g\in\mathrm{CO}(V)$ with
$gyg^{-1}\in y^{\Omega(V)}$. Then $\mu(g)\in\square$, and $g=c'g_0$ with
$c'\in\F^\times$, $g_0\in\GO(V)$ and $\ell(g_0)\in L(y)$; in particular
conjugation by $g$ fixes the $\Omega(V)$-class of every $y'\in\Omega(V)$
with $\ell(g_0)\in L(y')$. Indeed, $g_*L(y)=L(gyg^{-1})=L(y)$, whereas
$g_*\langle\rho_c\rangle=\langle\rho_{c\nu}\rangle$ if
$\mu(g)\notin\square$; writing $\mu(g)=c'^2$ and $g_0=c'^{-1}g$ we get
$g_0yg_0^{-1}\in y^{\Omega(V)}$, that is, $g_0\in\Omega(V)C_{\GO(V)}(y)$.

\emph{Case \textup{(N2)}}: $n\ge5$ odd, $\ve=-$, $q\equiv3\pmod4$. Then
$q=p^f$ with $f$ odd and $p\equiv3\pmod4$, so $\nu$ may be taken in
$\F_p$, $V$ has an $\F_p$-form $V_p$, and $\disc V_p=-\nu\in
\F_p^{\times2}$. Fix $c\in\F_p^\times$. Then $V_p\cong W_{2n-1}(c)\perp
W_1(c)\cong W_{2n-3}(c)\perp W_3(c)$ over $\F_p$, and we let
$y_1=J_{2n-1}\oplus J_1$ and $y_2=J_{2n-3}\oplus J_3$ be the corresponding
elements of $\Omega(V_p)$, all four blocks having discriminant $c$; thus
$\phi(y_i)=y_i$. By Proposition~\ref{prop:explicit-split},
$L(y_1)=L(y_2)=\langle\rho_c\rangle$, $y_1$ is real if and only if
$(\frac2{2n-1})=1$, and $y_2$ is real if and only if
$(\frac2{2n-3})(\frac23)=1$. Since $(2n-1,2n-3)\equiv(1,7)$ or $(5,3)
\pmod8$ according as $n\equiv1$ or $3\pmod4$, exactly one of them, say
$y_r$, is real, and the other, $y_s$, is not; as $-y_i$ is not unipotent,
the same holds in $S$. Let an automorphism $a$ fixing $[y_r]$ act by
$v\mapsto g\phi^j(v)g^{-1}$ on representatives.
Then $gy_rg^{-1}$ is unipotent and lies in $y_r^{\Omega(V)}\cup
(-y_r)^{\Omega(V)}$, hence in $y_r^{\Omega(V)}$, so by the key observation
$a$ fixes $[y_s]\ne[y_s]^{-1}$. Lemma~\ref{lem:rigid-real} with
$R=\{[y_r]\}$ and $C=[y_s]$ applies.

\emph{Case \textup{(N3)}}: $n\ge6$ even, $\ve=+$, $q\equiv3\pmod4$. Again
$f$ is odd and $p\equiv3\pmod4$; now $\disc V_p=1$. Fix $c\in\F_p^\times$
and let
\[
y=J_{2n-1}\oplus J_1,\qquad z=(J_1\oplus J_5)\oplus-(J_1\oplus J_{2n-7})
\]
in $\Omega(V_p)$, all blocks of discriminant $c$. By
Proposition~\ref{prop:explicit-split}, $L(y)=L(z)=\langle\rho_c\rangle$, $y$
is real if and only if $(\frac2{2n-1})=1$, that is, $4\mid n$, and $z$ is
real if and only if $(\frac25)(\frac2{2n-7})=1$, that is, $4\nmid n$. This
persists in $S$, and an automorphism fixing the $S$-class of the real one
among $y,z$ maps it into its own $\Omega(V)$-class: $-y$ is not unipotent;
for $n\ge8$, $-z$ and $z$ have different Jordan block sizes at the
eigenvalue $1$, so $-z\notin z^{\mathrm{CO}(V)}$; for $n=6$, the isometry
exchanging the two copies of $W_1(c)\perp W_5(c)$ is an involution whose
$(-1)$-eigenspace has dimension $6$ and square discriminant, so it lies in
$\Omega(V)$ and conjugates $z$ to $-z$. Now argue as in (N2).

\emph{Case \textup{(N1)}}: $n\ge5$ odd, $\ve=+$, $q\equiv1\pmod4$. Here
every element as in Proposition~\ref{prop:explicit-split} is real, since
$-1\in\square$. Let $y_1=J_{2n-1}\oplus J_1$ with both blocks of
discriminant $1$ and $y_2=J_{2n-3}\oplus J_3$ with both blocks of
discriminant $\nu$ \textup{(}possible as $\disc V=-1\in\square$\textup{)},
so that $L(y_1)=\langle\rho_1\rangle$, $L(y_2)=\langle\rho_\nu\rangle$ and
$L(y_1)\cap L(y_2)=1$. Let $\omega$ generate $\F_{q^n}^\times$, let
$\zeta=\omega^2$, of order $M=(q^n-1)/2$ and of degree $n$ over $\F_q$, and
let $E=\{\zeta^{\pm q^i}:0\le i<n\}$. Write $V=W\oplus W'$ with $W,W'$
totally singular, and let $x=(y,y^{-T})$ with $y\in\GL(W)$ having
eigenvalues $\zeta^{q^i}$. Since $q\ge5$ we have $q^{n-1}+q<M/2$. Hence
the $2n$ elements of $E$ are distinct and different from $\pm1$,
as $2q^{n-1}<M$.
Taking $y$ to be multiplication by $\zeta$ on $\F_{q^n}$, we see
that $x$ is the square of the isometry obtained from multiplication
by $\omega$ in the same embedding. Hence $x\in\Omega(V)$.
The spectra on $W$ and $W'$ are disjoint and inverse to each
other, so any isometric inverter interchanges these spaces. In dual bases it has the form
$\bigl(\begin{smallmatrix}0&A\\ A^{-T}&0\end{smallmatrix}\bigr)$
and hence has determinant $(-1)^n=-1$.
Thus $x$ is not real in $\Omega(V)$. As $4\mid q^n-1$, we have
$-1=\zeta^{M/2}$, and $-E=E$ would give $q^i\pm1\equiv M/2\pmod M$ for some
$i$, which is impossible since $0\le q^i-1<q^i+1<M/2$. So
$x^{-1}\notin(-x)^{\Omega(V)}$, and $[x]$ is not real. Similarly, for
$0<j<f$, $E^{p^j}=\pm E$ would give $p^j\mp q^i\equiv0$ or $M/2\pmod M$,
which is impossible as $0<|p^j\mp q^i|<M/2$. Now let $a\in A$ map
$X=\{[y_1],[y_2],[x]\}$ to $X^\iota=\{[y_1],[y_2],[x]^{-1}\}$. Since $a$
preserves element orders, $[x]^a=[x]^{-1}$, so $a$ has trivial field part.
Since $y_1$ and $y_2$ have different Jordan types, $a$ fixes $[y_1]$ and
$[y_2]$, and $a$ is induced by some $g\in\mathrm{CO}(V)$ with
$gy_ig^{-1}\in y_i^{\Omega(V)}$, these elements being unipotent. By the key
observation, $g=c'g_0$ with $\ell(g_0)\in L(y_1)\cap L(y_2)=1$, so $a$ is
inner and fixes $[x]\ne[x]^{-1}$, a contradiction.

\begin{proof}[Proof of Theorem~\ref{thm:orth-even}]
If $S$ is real it is NDCI. If $S$ is not real and $Z(\Omega)=1$, then
$n$ is odd (for $n$ even and $Z=1$ the group is real) and
Proposition~\ref{prop:orth-even-ci} provides a class-inverting
automorphism. The remaining non-real cases are exactly (N1)--(N3), which
are not NDCI by the arguments above.
\end{proof}

\section{Exceptional groups}\label{sec:exceptional}

\begin{theorem}\label{thm:exceptional}
Let $S$ be one of the simple groups ${}^2B_2(q)$ $(q=2^{2m+1}\ge8)$,
${}^2G_2(q)$ $(q=3^{2m+1}\ge27)$, ${}^2F_4(q)$ $(q=2^{2m+1}\ge8)$,
${}^2F_4(2)'$, ${}^3D_4(q)$, $G_2(q)$ $(q\ge3)$, $F_4(q)$, $E_6(q)$,
${}^2E_6(q)$, $E_7(q)$, $E_8(q)$. Then $S$ is an NDCI-group if and only
if $S\cong{}^3D_4(q)$.
\end{theorem}

The groups $G_2(2)'\cong\PSU_3(3)$ and ${}^2G_2(3)'\cong\PSL_2(8)$ are
NDCI by Theorem~\ref{thm:linear-unitary}. The group ${}^3D_4(q)$ is real
\cite[Theorem~1.2(vi)]{TiepZalesski2005},
\cite[Theorem~1]{VdovinGalt2010}, hence NDCI.

For each remaining group we will find a class $C$ such that
$C^{-1}\notin C^A$. Then $\{C\}$ is a witness. We use the description
of outer automorphisms in \cite[Theorem~2.5.12]{GLS3}.

For the Tits group take the class $8a$ in Table~\ref{tab:sporadic}.
For the Suzuki and small Ree groups the outer automorphism group
has odd order. In the Suzuki group the elements of order four form
two mutually inverse classes \cite[\S10 and Proposition~18]{Suzuki1962}.
In the small Ree group the elements of order three form three classes
$X,T,T^{-1}$ with $T$ non-real \cite[Theorem~(2) and Ch.~III, \S7]{Ward1966}.
In each case the pair of non-real classes of the indicated order is
invariant and therefore fixed pointwise by $A$ (in the Ree case
the third class is necessarily real).

\subsection{Lang--Steinberg labels}

Let $\mathbf G$ be a simple simply connected algebraic group over
$\overline{\F}_p$ with a Steinberg endomorphism $F$, so that
$S=\mathbf G^F/Z(\mathbf G^F)$. For $x\in\mathbf G^F$ put
$\mathcal A(x)=C_{\mathbf G}(x)/C_{\mathbf G}(x)^\circ$ and let
$\mathbf X$ be the $\mathbf G$-class of $x$. If $\mathcal A(x)$ is
abelian, the map sending the $\mathbf G^F$-class of $hxh^{-1}\in\mathbf
X^F$ to the class of $h^{-1}F(h)\in C_{\mathbf G}(x)$ is a bijection onto
$H^1(F,\mathcal A(x))=\mathcal A(x)/(F-1)\mathcal A(x)$
\cite[I.2.7 and I.3.4]{SpringerSteinberg1970}, \cite[Ch.~3]{DigneMichel1991}; we
call it the \emph{label}.

\begin{lemma}\label{lem:labels}
Let $x\in\mathbf G^F$ with $\mathcal A(x)$ abelian.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $nxn^{-1}=x^{-1}$ with $n\in\mathbf G$, then $n^{-1}F(n)\in
C_{\mathbf G}(x)$, and inversion maps the label $c$ to $\theta(c)+c_0$,
where $\theta$ is induced by conjugation by $n^{-1}$ and $c_0$ is the
class of $n^{-1}F(n)$.
\item If $g\in\mathbf G$ and $g^{-1}F(g)=\zeta\in Z(\mathbf G)$, the
diagonal automorphism induced by $g$ maps the label $c$ to $c+\bar\zeta$.
\item If $\alpha$ is a bijective endomorphism of $\mathbf G$ commuting
with $F$ and fixing $x$, then $\alpha$ maps the label $c$ to
$\alpha_*(c)$.
\item If $\zeta\in Z(\mathbf G)^F$ and $kxk^{-1}=\zeta x$ with
$k\in\mathbf G$, then $y\mapsto\zeta y$ maps the label $c$ to
$\kappa(c)+c_k$, where $\kappa$ is induced by conjugation by $k^{-1}$
and $c_k$ is the class of $k^{-1}F(k)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $x'=hxh^{-1}$ with label $c=[h^{-1}F(h)]$. (i) $n^{-1}F(n)$
centralizes $x$ because $F(x^{-1})=x^{-1}$; then $x'^{-1}=(hn)x(hn)^{-1}$
and $(hn)^{-1}F(hn)=(n^{-1}h^{-1}F(h)n)(n^{-1}F(n))$. Two choices of $n$
differ by $C_{\mathbf G}(x)$, which acts trivially on the abelian group
$\mathcal A(x)$, and $\theta$ commutes with the action of $F$ on
$\mathcal A(x)$ since $F(n)\in nC_{\mathbf G}(x)$; so the formula is well
defined on $H^1(F,\mathcal A(x))$. (ii) $gx'g^{-1}=(gh)x(gh)^{-1}$ and
$(gh)^{-1}F(gh)=h^{-1}\zeta F(h)$. (iii) $\alpha(x')=\alpha(h)x
\alpha(h)^{-1}$ and $\alpha(h)^{-1}F(\alpha(h))=\alpha(h^{-1}F(h))$.
(iv) $\zeta x'=(hk)x(hk)^{-1}$ and $(hk)^{-1}F(hk)=
(k^{-1}h^{-1}F(h)k)(k^{-1}F(k))$.
\end{proof}

\subsection{Choosing representatives}
We choose $x_0\in\mathbf G^F$ conjugate in $\mathbf G$ to its inverse
and fixed by the field and graph generators, including the exceptional
isogenies where appropriate. The component group will have a cyclic
direct factor of order at least three on which inversion of classes
induces a reflection.

\emph{The witnesses.} Let $s\in\mathbf G$ be semisimple and
$H=C_{\mathbf G}(s)$, which is connected as $\mathbf G$ is simply
connected \cite[II.3.9]{SpringerSteinberg1970}. Let $u\in H$ be regular
unipotent, and let $U_H$ be the unipotent radical of the unique Borel
subgroup of $H$ containing $u$ \cite[Lemma~3.2 and
Theorem~3.3]{Steinberg1965}. If $H$ is semisimple, then
$C_{\mathbf G}(su)=C_H(u)=Z(H)\times C_{U_H}(u)$, and $C_{U_H}(u)$ is
connected if $p$ is good for $H$
\cite[Theorems~4.11 and~4.12]{Springer1966}. In the table below $H$ is
semisimple
of type~$A$, so every $p$ is good for $H$ and $\mathcal A(su)=Z(H)$. The
element $s$ is conjugate to $\varpi_j^\vee(\zeta_m)$, where
$\varpi_j^\vee$ is a fundamental coweight (nodes numbered as in the
Planches of \cite{Bourbaki46}; for the nodes in the table the
corresponding row of the inverse Cartan matrix is integral, so
$\varpi_j^\vee\in Q^\vee$), $m=a_j$ is the coefficient of the highest
root at the node $j$, and $\zeta_m$ is a primitive $m$-th root of unity.
Its $\mathbf G$-class is the only class of elements of order $m$ whose
centralizer has a root system of the given type, namely the one obtained
by deleting the node $j$ from the extended Dynkin diagram (Kac
coordinates; \cite[Ch.~VI, \S2]{Bourbaki46}, \cite[Ch.~8]{Kac1990}).
Centres are groups of $\bar\F_p$-points; thus $Z(E_6)=1$ if $p=3$ and
$Z(E_7)=1$ if $p=2$. The centre $Z(H)$ is the intersection of the kernels
of the roots of $H$; since the character group of the maximal torus is
the weight lattice $P$ and the root lattice of $H$ has index $a_j=m$ in
the root lattice $Q$, the order of $Z(H)$ is the $p'$-part of
$|P/Q|\,m$, which is $|Z(\mathbf G)|\,m$ under the conditions of the
table. Since $\alpha_j(s)$ has order $m$ for the indicated torus
representative, $\langle s\rangle$ intersects $Z(\mathbf G)$ trivially.
Thus $Z(H)=Z(\mathbf G)\times\langle s\rangle$.
Since $s^k$ ($k$ prime to $m$) has the same order
and centralizer, this class is stable under inversion and under all
Frobenius maps. By the Lang--Steinberg theorem we may therefore choose
$s\in\mathbf G^{F_p}$ (when $p\not\equiv1\pmod m$, such an $s$ lies in a
non-split torus), and then $u\in H^{F_p}$. The element $x_0=su$ is
$\mathbf G$-conjugate to $x_0^{-1}$. Indeed, if $gsg^{-1}=s^{-1}$, then $gug^{-1}$
and $u^{-1}$ are regular unipotent in $H$, hence $H$-conjugate.
Write $\omega=\zeta_3$ and $i=\zeta_4$ in the table.
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lllll}
\toprule
$\mathbf G$ & $s$ & type of $H$ & $Z(H)$ & condition\\
\midrule
$G_2$ & $\varpi_1^\vee(\omega)$, order $3$ & $A_2$ & $\Z/3=\langle s\rangle$ & $p\ne3$\\
$F_4$ & $\varpi_2^\vee(\omega)$, order $3$ & $A_2+\tilde A_2$ & $\Z/3=\langle s\rangle$ & $p\ne3$\\
$F_4$ & $\varpi_3^\vee(i)$, order $4$ & $A_3+\tilde A_1$ & $\Z/4=\langle s\rangle$ & $p\ne2$\\
$E_6$ & $\varpi_4^\vee(\omega)$, order $3$ & $3A_2$ & $Z(\mathbf G)\times\langle s\rangle\cong(\Z/3)^2$ & $p\ne3$\\
$E_7$ & $\varpi_3^\vee(\omega)$, order $3$ & $A_2+A_5$ & $Z(\mathbf G)\times\langle s\rangle$ ($\Z/6$, resp.\ $\Z/3$ if $p=2$) & $p\ne3$\\
$E_8$ & $\varpi_2^\vee(\omega)$, order $3$ & $A_8$ & $\Z/3=\langle s\rangle$ & $p\ne3$\\
$E_8$ & $\varpi_5^\vee(\zeta_5)$, order $5$ & $A_4+A_4$ & $\Z/5=\langle s\rangle$ & $p\ne5$\\
\bottomrule
\end{tabular}
\end{center}

For $G_2$ with $p\ne3$, $F_4$ with $p$ odd, $E_7$ with $p\ne3$
and $E_8$, only field automorphisms need be considered besides
diagonal automorphisms. Use the order-four row for $F_4$ in odd
characteristic and the order-three row for $E_8$ unless $p=3$,
when we use the order-five row.

For $F_4$ in characteristic two, let $\sigma$ be the exceptional
isogeny with $\sigma^2=F_2$. Use the order-three row. The class of
$s$ is $\sigma$-stable by uniqueness, so we can take $s$ fixed by
$\sigma$ and then a regular unipotent $u$ of $H$ fixed by $\sigma$,
by Lang--Steinberg. This works both for $F_4(q)$ and for
${}^2F_4(q)$ with $q\ge8$, since $F$ is a power of $\sigma$ and
$\sigma$ generates the outer action in each case.

For either form of $E_6$, let $\gamma$ be the pinned graph
automorphism, so $\mathbf G^\gamma$ has type $F_4$ and
$F=F_q$ or $\gamma F_q$. Modulo inner and diagonal automorphisms
the outer action is generated by $\gamma$ and $F_p$. Suppose $p\ne3$. The torus representative
$\varpi_4^\vee(\omega)$ lies in this $F_4$. Its centralizer in
$\mathbf G$ has type $3A_2$ with simple systems
$\{\alpha_1,\alpha_3\}$, $\{\alpha_5,\alpha_6\}$ and
$\{\alpha_2,-\tilde\alpha\}$, where $\tilde\alpha$ is the highest
root. The automorphism $\gamma$ interchanges the first two factors
and fixes the third pointwise. Thus the centralizer in $F_4$ has
type $A_2+\tilde A_2$, with the diagonal factor in the first two
copies and the remaining factor. By uniqueness of the corresponding
$F_4$-class and Lang--Steinberg, choose $s\in F_4(p)$ conjugate in
$F_4$ to this representative. A regular unipotent
$u\in C_{F_4}(s)^{F_p}$ is regular in $H$, as its images in all
three adjoint factors are regular. Hence $x_0=su$ is fixed by
both $\gamma$ and $F_p$.

\emph{Regular unipotent witnesses for $p=3$.} Let $\mathbf G$ be of type
$G_2$, $E_6$ or $E_7$, and let $p=3$. Then $Z(\mathbf G)=1$ for $G_2$
and $E_6$, and $Z(\mathbf G)=\langle z\rangle\cong\Z/2$ for $E_7$. Let
$u_0\in\mathbf G^{F_3}$ be regular unipotent. For $E_6$ we take $u_0$
fixed by $\gamma$, for instance the product of the root elements
$x_\alpha(1)$ over the simple roots $\alpha$, taken in an order in which
the roots of each $\gamma$-orbit are consecutive. The two roots
in each orbit of length two are orthogonal, so the corresponding
factors commute. This element is regular by
\cite[Lemma~3.2 and Theorem~3.3]{Steinberg1965}. For $G_2$ we take
$u_0\in{}^2G_2(3)=\mathbf G^\tau$, where $\tau$ is the exceptional
isogeny with $\tau^2=F_3$; such $u_0$ exists by the Lang--Steinberg
theorem, because the regular unipotent class is $\tau$-stable. Then
$u_0\in\mathbf G^F$ for $F=F_3^f$ and, for $E_6$, also for $F=\gamma
F_3^f$. Let $U$ be the unipotent radical of the unique Borel subgroup of
$\mathbf G$ containing $u_0$. By \cite[Theorem~4.12]{Springer1966},
$C_{\mathbf G}(u_0)=Z(\mathbf G)\times C_U(u_0)$ and $u_0\notin
C_U(u_0)^\circ$, and by \cite{Lou1968} (see also
\cite[Remark~4.13(a)]{Springer1966}) the group $C_U(u_0)/C_U(u_0)^\circ$
has order $3$. Hence
\[
\mathcal A(u_0)=Z(\mathbf G)\times\langle\bar u_0\rangle\cong
Z(\mathbf G)\times\Z/3,\qquad \bar u_0=u_0C_{\mathbf G}(u_0)^\circ.
\]
Take $x_0=u_0$. It is conjugate to its inverse in $\mathbf G$ by
uniqueness of the regular unipotent class
\cite[Theorem~3.3]{Steinberg1965}. In type $G_2$ the exceptional
isogeny $\tau$ generates the outer action, and in both forms of
$E_6$ we have arranged that $\gamma$ and $F_3$ fix $u_0$.

\subsection{Passing to the simple quotient}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:exceptional}]
It remains to treat the groups for which we chose $x_0$ above.
Write $\mathcal A(x_0)=Z(\mathbf G)\times B$,
where $B=\langle s\rangle$ in the semisimple construction and
$B=\langle\bar u_0\rangle$ in the regular unipotent construction.
In either case $B$ is cyclic of order at least three. Since $F$
acts trivially on $B$, projection gives a surjection
$H^1(F,\mathcal A(x_0))\to B$. Write $b$ for the projected label.
An element inverting $x_0$ inverts its semisimple part $s$ in
the first construction and inverts $\bar u_0$ in the second.
Thus by Lemma~\ref{lem:labels}(i), inversion sends $b$ to $b_0-b$,
where $b_0$ is the projection of $c_0$.
By Lemma~\ref{lem:labels}(ii), diagonal automorphisms translate
labels by elements from $Z(\mathbf G)$ and so preserve $b$.
The chosen field and graph generators fix $x_0$ and the generator
of $B$, hence also preserve $b$ by Lemma~\ref{lem:labels}(iii).

We check that $b$ survives passage to the simple quotient.
A nontrivial central multiple of a unipotent element is not unipotent.
In type $E_7$ a nontrivial central multiple of $s$ has order six
instead of three. Only type $E_6$ with $|Z(\mathbf G)^F|=3$ remains.
Let $z$ generate this centre. If multiplication by $z$ does not
preserve the geometric class, neither does multiplication by $z^{-1}$,
so there is no fusion within it. Otherwise take $k$ with
$kx_0k^{-1}=zx_0$. Then $k^{-1}sk=z^{-1}s$, so multiplication by $z$
induces a translation $b\mapsto b+t$ by Lemma~\ref{lem:labels}(iv).
The graph automorphism $\gamma$ fixes $b$ and conjugates this
permutation to its inverse since $\gamma(z)=z^{-1}$. Hence $2t=0$
in $\Z/3$, giving $t=0$.

It follows that $b$ is well defined on the resulting simple-group
classes and is constant on each $A$-orbit. Choose $b$ with $2b\ne b_0$.
For a simple-group class $C$ with projected label $b$, we now
have $C^{-1}\notin C^A$. Theorem~\ref{thm:B} completes the proof.
\end{proof}

\section{Completion of the classification}\label{sec:main-proofs}

\begin{proof}[Proof of Theorems~\ref{thm:C} and~\ref{thm:D}]
We apply the classification of finite simple groups.
Theorems~\ref{thm:alternating} and~\ref{thm:sporadic} cover the
alternating groups, sporadic groups and the Tits group.
Theorems~\ref{thm:linear-unitary}, \ref{thm:symplectic},
\ref{thm:orth-odd}, \ref{thm:orth-even} and~\ref{thm:exceptional}
cover the groups of Lie type, using
$\Omega_{2n+1}(q)\cong\PSp_{2n}(q)$ in even characteristic.
The derived groups of $\PSp_4(2)$, $G_2(2)$ and ${}^2G_2(3)$
are respectively $A_6$, $\PSU_3(3)$ and $\PSL_2(8)$, all included
in the list. This proves Theorem~\ref{thm:C}.

In each family the positive cases are real or have an explicit
class-inverting automorphism, with the sole exceptions
$n=d\in\{3,5\}$ of Theorem~\ref{thm:linear-unitary}. That theorem
also rules out a class-inverting automorphism in those cases.
Conversely, Corollary~\ref{cor:class-inverting} rules out such an
automorphism in every non-NDCI group. This proves Theorem~\ref{thm:D}.
\end{proof}

\subsection*{AI disclosure}
We used ChatGPT-6.1~Astra and ChatGPT-6.3~Astra in preparing this manuscript. We have reviewed the current manuscript only briefly and have not yet verified all the AI-assisted arguments in detail.

\clearpage
\appendix
\section{Computational checks}\label{app:computations}

Of the computations reported here, only the character-table checks for the sporadic groups and the Tits group enter the proofs. We used \textsc{GAP} 4.16.1 \cite{GAP} with \textsc{CTblLib} 1.3 \cite{CTblLib} and \textsc{Magma} V2.29-3 \cite{Magma}. Run the scripts from the \texttt{anc/} directory as described in \texttt{index.json}.

\subsection*{Character tables}
For Table~\ref{tab:sporadic}, \texttt{anc/table1.gap} computes inversion from the inverse power map. When $|\Out(S)|=2$, each two-element fibre of the class fusion into $S.2$ gives a transposition of the outer automorphism. The script verifies the certificates and the reality of $J_1$ and $J_2$. We also checked $A_n$ for $5\le n\le19$, using reality for $A_6$.

\subsection*{The orbit test}
In Tables~\ref{tab:typeA} and~\ref{tab:other}, $A$ is the group induced by $\Aut(S)$ on the nonidentity classes of $S$, and $\iota$ is inversion on these classes. The number $k$ counts all conjugacy classes, including the identity. The column c.i.\ tests $\iota\in A$, with \emph{real} denoting $\iota=1$ in Table~\ref{tab:other}. The NDCI column tests $\iota\in A^\star$.

For a permutation group $P$ on the nonidentity classes let $c(g)$ denote the number of cycles of $g$. By Burnside's lemma the number of orbits on subsets of these classes is
\[
  b(P)=\frac{1}{|P|}\sum_{g\in P}2^{c(g)}.
\]
As $A\le\langle A,\iota\rangle$, inversion preserves every $A$-orbit on subsets exactly when $b(A)=b(\langle A,\iota\rangle)$.

\subsection*{Classical groups}
For a classical group $S=\widetilde S/Z$, we compute the classes of the quasisimple matrix group $\widetilde S$ and a class identification map in \textsc{Magma}. The $S$-classes are the orbits of $Z$ acting by multiplication on these classes. We obtain $A$ and $\iota$ by applying generators of the outer action and inversion to representatives. We use diagonal conjugations, similitudes, isometries outside $\Omega$, transpose--inverse and field automorphisms as appropriate. For $\PSp_4(2^f)$ and $\POmega^+_8(q)$ we use \texttt{AutomorphismGroup} on a permutation representation to include the exceptional graph automorphism and triality, respectively.

The file \texttt{anc/classical.csv} lists the 172 classical cases in Tables~\ref{tab:typeA} and~\ref{tab:other}. The script \texttt{anc/classical.magma} recomputes the class count, $|A|$ and both verdicts for any selected row. In the CSV file a real group has a positive entry in the class-inverting column.

\subsection*{Exceptional groups}
The script \texttt{anc/exceptional.gap} checks reality or exhibits a non-real class fixed by all automorphisms. Where extension tables are available, we check that the class lies in a singleton fusion fibre for each outer generator. In Table~\ref{tab:other} a dash means that only reality was used, and an asterisk marks an order obtained from theory. For $E_6(2)$ the graph involution fixes $F_4(2)$ pointwise, and the fusion from $F_4(2)$ gives a non-real class in $E_6(2)$. For ${}^2F_4(8)$ the outer group of order three fixes both non-real classes of order twelve, $12b$ and $12c$.

\subsection*{Further checks}
The even-dimensional orthogonal block calculation was checked on 127 configurations in 14 groups. The witnesses in cases (N1) and (N2) of Section~\ref{sec:orth-even} were tested against the full automorphism action up to $\POmega^+_{10}(81)$ and $\POmega^-_{18}(3)$, respectively. The pair in (N3) was checked in 11 groups including $\POmega^+_{24}(3)$, $\POmega^+_{20}(7)$ and $\POmega^+_{12}(27)$. For the characteristic-three regular unipotent representatives, the checks included $G_2(3^f)$ for $1\le f\le6$ and $E_6(q),E_7(q)$ for $q\in\{3,9,27\}$.

\clearpage
\begin{table}[p]
\caption{Linear and unitary groups. Here $d=\gcd(n,q-1)$ for $\PSL_n(q)$ and $d=\gcd(n,q+1)$ for $\PSU_n(q)$.}\label{tab:typeA}
\centering\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}[t]{@{}lrrrcc@{}}
\toprule
$S$ & $d$ & $k$ & $|A|$ & c.i. & NDCI\\
\midrule
$\PSL_{2}(4)$ & 1 & 5 & 2 & yes & yes\\
$\PSL_{2}(5)$ & 2 & 5 & 2 & yes & yes\\
$\PSL_{2}(7)$ & 2 & 6 & 2 & yes & yes\\
$\PSL_{2}(8)$ & 1 & 9 & 3 & yes & yes\\
$\PSL_{2}(9)$ & 2 & 7 & 4 & yes & yes\\
$\PSL_{2}(11)$ & 2 & 8 & 2 & yes & yes\\
$\PSL_{2}(13)$ & 2 & 9 & 2 & yes & yes\\
$\PSL_{2}(16)$ & 1 & 17 & 4 & yes & yes\\
$\PSL_{2}(17)$ & 2 & 11 & 2 & yes & yes\\
$\PSL_{2}(19)$ & 2 & 12 & 2 & yes & yes\\
$\PSL_{2}(23)$ & 2 & 14 & 2 & yes & yes\\
$\PSL_{2}(25)$ & 2 & 15 & 4 & yes & yes\\
$\PSL_{2}(27)$ & 2 & 16 & 6 & yes & yes\\
$\PSL_{2}(29)$ & 2 & 17 & 2 & yes & yes\\
$\PSL_{2}(31)$ & 2 & 18 & 2 & yes & yes\\
$\PSL_{2}(32)$ & 1 & 33 & 5 & yes & yes\\
$\PSL_{2}(49)$ & 2 & 27 & 4 & yes & yes\\
$\PSL_{2}(64)$ & 1 & 65 & 6 & yes & yes\\
$\PSL_{2}(81)$ & 2 & 43 & 8 & yes & yes\\
$\PSL_{3}(2)$ & 1 & 6 & 2 & yes & yes\\
$\PSL_{3}(3)$ & 1 & 12 & 2 & yes & yes\\
$\PSL_{3}(4)$ & 3 & 10 & 12 & no & yes\\
$\PSL_{3}(5)$ & 1 & 30 & 2 & yes & yes\\
$\PSL_{3}(7)$ & 3 & 22 & 6 & no & yes\\
$\PSL_{3}(8)$ & 1 & 72 & 6 & yes & yes\\
$\PSL_{3}(9)$ & 1 & 90 & 4 & yes & yes\\
$\PSL_{3}(11)$ & 1 & 132 & 2 & yes & yes\\
$\PSL_{3}(13)$ & 3 & 64 & 6 & no & yes\\
$\PSL_{3}(16)$ & 3 & 94 & 24 & no & yes\\
$\PSL_{3}(19)$ & 3 & 130 & 6 & no & yes\\
$\PSL_{3}(25)$ & 3 & 220 & 12 & no & yes\\
$\PSL_{3}(31)$ & 3 & 334 & 6 & no & yes\\
$\PSL_{3}(37)$ & 3 & 472 & 6 & no & yes\\
$\PSL_{3}(43)$ & 3 & 634 & 6 & no & yes\\
$\PSL_{3}(49)$ & 3 & 820 & 12 & no & yes\\
$\PSL_{3}(64)$ & 3 & 1390 & 36 & no & yes\\
\bottomrule
\end{tabular}\hfill
\begin{tabular}[t]{@{}lrrrcc@{}}
\toprule
$S$ & $d$ & $k$ & $|A|$ & c.i. & NDCI\\
\midrule
$\PSL_{4}(2)$ & 1 & 14 & 2 & yes & yes\\
$\PSL_{4}(3)$ & 2 & 29 & 4 & yes & yes\\
$\PSL_{4}(4)$ & 1 & 84 & 4 & yes & yes\\
$\PSL_{4}(5)$ & 4 & 49 & 8 & no & no\\
$\PSL_{4}(7)$ & 2 & 217 & 4 & yes & yes\\
$\PSL_{4}(8)$ & 1 & 584 & 6 & yes & yes\\
$\PSL_{4}(9)$ & 4 & 219 & 16 & no & no\\
$\PSL_{4}(11)$ & 2 & 757 & 4 & yes & yes\\
$\PSL_{4}(13)$ & 4 & 613 & 8 & no & no\\
$\PSL_{4}(17)$ & 4 & 1327 & 8 & no & no\\
$\PSL_{4}(19)$ & 2 & 3661 & 4 & yes & yes\\
$\PSL_{4}(23)$ & 2 & 6409 & 4 & yes & yes\\
$\PSL_{4}(25)$ & 4 & 4099 & 16 & no & no\\
$\PSL_{4}(27)$ & 2 & 10277 & 12 & yes & yes\\
$\PSL_{5}(2)$ & 1 & 27 & 2 & yes & yes\\
$\PSL_{5}(3)$ & 1 & 116 & 2 & yes & yes\\
$\PSL_{5}(4)$ & 1 & 335 & 4 & yes & yes\\
$\PSL_{5}(5)$ & 1 & 774 & 2 & yes & yes\\
$\PSL_{5}(7)$ & 1 & 2792 & 2 & yes & yes\\
$\PSL_{5}(11)$ & 5 & 3224 & 10 & no & yes\\
$\PSL_{5}(16)$ & 5 & 13983 & 40 & no & yes\\
$\PSL_{5}(31)$ & 5 & 190860 & 10 & no & yes\\
$\PSL_{6}(2)$ & 1 & 60 & 2 & yes & yes\\
$\PSL_{6}(3)$ & 2 & 204 & 4 & yes & yes\\
$\PSL_{6}(4)$ & 3 & 470 & 12 & no & no\\
$\PSL_{6}(5)$ & 2 & 2010 & 4 & yes & yes\\
$\PSL_{6}(7)$ & 6 & 3324 & 12 & no & no\\
$\PSL_{6}(9)$ & 2 & 33390 & 8 & yes & yes\\
$\PSL_{6}(11)$ & 2 & 88836 & 4 & yes & yes\\
$\PSL_{6}(13)$ & 6 & 67188 & 12 & no & no\\
$\PSL_{7}(2)$ & 1 & 117 & 2 & yes & yes\\
$\PSL_{7}(3)$ & 1 & 1076 & 2 & yes & yes\\
$\PSL_{7}(8)$ & 7 & 42795 & 42 & no & no\\
$\PSL_{8}(2)$ & 1 & 246 & 2 & yes & yes\\
$\PSL_{8}(3)$ & 2 & 1716 & 4 & yes & yes\\
$\PSL_{8}(5)$ & 4 & 24590 & 8 & no & no\\
$\PSL_{9}(4)$ & 3 & 29164 & 12 & no & no\\
$\PSL_{10}(3)$ & 2 & 14968 & 4 & yes & yes\\
\bottomrule
\end{tabular}\hfill
\begin{tabular}[t]{@{}lrrrcc@{}}
\toprule
$S$ & $d$ & $k$ & $|A|$ & c.i. & NDCI\\
\midrule
$\PSU_{3}(3)$ & 1 & 14 & 2 & yes & yes\\
$\PSU_{3}(4)$ & 1 & 22 & 4 & yes & yes\\
$\PSU_{3}(5)$ & 3 & 14 & 6 & no & yes\\
$\PSU_{3}(7)$ & 1 & 58 & 2 & yes & yes\\
$\PSU_{3}(8)$ & 3 & 28 & 18 & no & yes\\
$\PSU_{3}(9)$ & 1 & 92 & 4 & yes & yes\\
$\PSU_{3}(11)$ & 3 & 48 & 6 & no & yes\\
$\PSU_{3}(16)$ & 1 & 274 & 8 & yes & yes\\
$\PSU_{3}(17)$ & 3 & 106 & 6 & no & yes\\
$\PSU_{3}(23)$ & 3 & 188 & 6 & no & yes\\
$\PSU_{3}(29)$ & 3 & 294 & 6 & no & yes\\
$\PSU_{3}(32)$ & 3 & 356 & 30 & no & yes\\
$\PSU_{4}(2)$ & 1 & 20 & 2 & yes & yes\\
$\PSU_{4}(3)$ & 4 & 20 & 8 & no & no\\
$\PSU_{4}(4)$ & 1 & 94 & 4 & yes & yes\\
$\PSU_{4}(5)$ & 2 & 97 & 4 & yes & yes\\
$\PSU_{4}(7)$ & 4 & 116 & 8 & no & no\\
$\PSU_{4}(8)$ & 1 & 602 & 6 & yes & yes\\
$\PSU_{4}(9)$ & 2 & 441 & 8 & yes & yes\\
$\PSU_{4}(11)$ & 4 & 388 & 8 & no & no\\
$\PSU_{4}(13)$ & 2 & 1233 & 4 & yes & yes\\
$\PSU_{5}(2)$ & 1 & 47 & 2 & yes & yes\\
$\PSU_{5}(3)$ & 1 & 150 & 2 & yes & yes\\
$\PSU_{5}(4)$ & 5 & 83 & 20 & no & yes\\
$\PSU_{5}(9)$ & 5 & 1520 & 20 & no & yes\\
$\PSU_{5}(19)$ & 5 & 27674 & 10 & no & yes\\
$\PSU_{6}(2)$ & 3 & 46 & 6 & no & no\\
$\PSU_{6}(3)$ & 2 & 264 & 4 & yes & yes\\
$\PSU_{6}(5)$ & 6 & 752 & 12 & no & no\\
$\PSU_{6}(7)$ & 2 & 10380 & 4 & yes & yes\\
$\PSU_{6}(8)$ & 3 & 12954 & 18 & no & no\\
$\PSU_{7}(2)$ & 1 & 239 & 2 & yes & yes\\
$\PSU_{8}(3)$ & 4 & 1180 & 8 & no & no\\
$\PSU_{8}(5)$ & 2 & 54216 & 4 & yes & yes\\
$\PSU_{9}(2)$ & 3 & 402 & 6 & no & no\\
\bottomrule
\end{tabular}
\end{table}
\clearpage
\begin{table}[!ht]
\caption{Symplectic, orthogonal and exceptional groups. An asterisk marks a value obtained from theory.}\label{tab:other}
\centering\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}[t]{@{}lrrcc@{}}
\toprule
$S$ & $k$ & $|A|$ & c.i. & NDCI\\
\midrule
$\PSp_4(3)$ & 20 & 2 & yes & yes\\
$\PSp_4(5)$ & 34 & 2 & real & yes\\
$\PSp_4(7)$ & 52 & 2 & yes & yes\\
$\PSp_4(9)$ & 74 & 4 & real & yes\\
$\PSp_4(11)$ & 100 & 2 & yes & yes\\
$\PSp_4(19)$ & 244 & 2 & yes & yes\\
$\PSp_4(27)$ & 452 & 6 & yes & yes\\
$\PSp_6(3)$ & 74 & 2 & yes & yes\\
$\PSp_6(5)$ & 179 & 2 & real & yes\\
$\PSp_6(7)$ & 364 & 2 & yes & yes\\
$\PSp_8(3)$ & 278 & 2 & yes & yes\\
$\PSp_8(5)$ & 974 & 2 & real & yes\\
$\PSp_8(7)$ & 2654 & 2 & yes & yes\\
$\PSp_{10}(3)$ & 940 & 2 & yes & yes\\
$\PSp_{12}(3)$ & 3141 & 2 & yes & yes\\
$\PSp_4(4)$ & 27 & 4 & real & yes\\
$\PSp_4(8)$ & 83 & 6 & real & yes\\
$\PSp_4(16)$ & 291 & 8 & real & yes\\
$\PSp_6(2)$ & 30 & 1 & real & yes\\
$\PSp_6(4)$ & 120 & 2 & real & yes\\
$\PSp_8(2)$ & 81 & 1 & real & yes\\
$\PSp_{10}(2)$ & 198 & 1 & real & yes\\
\midrule
$\Omega_7(3)$ & 58 & 2 & no & no\\
$\Omega_7(5)$ & 144 & 2 & real & yes\\
$\Omega_7(7)$ & 302 & 2 & no & no\\
$\Omega_7(11)$ & 930 & 2 & no & no\\
$\Omega_7(19)$ & 4106 & 2 & no & no\\
\bottomrule
\end{tabular}\hfill
\begin{tabular}[t]{@{}lrrcc@{}}
\toprule
$S$ & $k$ & $|A|$ & c.i. & NDCI\\
\midrule
$\Omega_7(27)$ & 11122 & 6 & no & no\\
$\Omega_9(3)$ & 218 & 2 & real & yes\\
$\Omega_9(5)$ & 782 & 2 & real & yes\\
$\Omega_9(7)$ & 2198 & 2 & real & yes\\
$\Omega_{11}(3)$ & 668 & 2 & no & no\\
$\Omega_{13}(3)$ & 2216 & 2 & no & no\\
\midrule
$\POmega^+_8(2)$ & 53 & 6 & real & yes\\
$\POmega^+_8(3)$ & 114 & 24 & real & yes\\
$\POmega^-_8(2)$ & 39 & 2 & real & yes\\
$\POmega^-_8(3)$ & 112 & 4 & real & yes\\
$\POmega^+_{10}(2)$ & 97 & 2 & yes & yes\\
$\POmega^-_{10}(2)$ & 115 & 2 & yes & yes\\
$\POmega^+_{10}(3)$ & 393 & 4 & yes & yes\\
$\POmega^-_{10}(3)$ & 226 & 8 & no & no\\
$\POmega^+_{10}(4)$ & 1543 & 4 & yes & yes\\
$\POmega^-_{10}(4)$ & 1593 & 4 & yes & yes\\
$\POmega^+_{10}(5)$ & 1327 & 8 & no & no\\
$\POmega^-_{10}(5)$ & 2633 & 4 & yes & yes\\
$\POmega^+_{10}(7)$ & 11293 & 4 & yes & yes\\
$\POmega^-_{10}(7)$ & 5714 & 8 & no & no\\
$\POmega^+_{10}(8)$ & 38635 & 6 & yes & yes\\
$\POmega^-_{10}(8)$ & 38797 & 6 & yes & yes\\
$\POmega^+_{10}(9)$ & 18095 & 16 & no & no\\
$\POmega^-_{10}(9)$ & 36205 & 8 & yes & yes\\
$\POmega^+_{12}(2)$ & 271 & 2 & real & yes\\
$\POmega^-_{12}(2)$ & 237 & 2 & real & yes\\
\bottomrule
\end{tabular}\hfill
\begin{tabular}[t]{@{}lrrcc@{}}
\toprule
$S$ & $k$ & $|A|$ & c.i. & NDCI\\
\midrule
$\POmega^+_{12}(3)$ & 864 & 8 & no & no\\
$\POmega^-_{12}(3)$ & 1326 & 4 & real & yes\\
$\POmega^+_{12}(5)$ & 7218 & 8 & real & yes\\
$\POmega^+_{14}(2)$ & 541 & 2 & yes & yes\\
$\POmega^-_{14}(2)$ & 587 & 2 & yes & yes\\
$\POmega^+_{14}(3)$ & 4285 & 4 & yes & yes\\
$\POmega^-_{14}(3)$ & 2271 & 8 & no & no\\
$\POmega^+_{16}(3)$ & 7514 & 8 & no & no\\
$\POmega^+_{18}(2)$ & 2663 & 2 & yes & yes\\
$\POmega^-_{18}(2)$ & 2779 & 2 & yes & yes\\
\midrule
${}^2B_2(8)$ & 11 & 3 & no & no\\
${}^2B_2(32)$ & 35 & 5 & no & no\\
${}^2G_2(27)$ & 35 & 3 & no & no\\
${}^2F_4(2)'$ & 22 & 2 & no & no\\
$G_2(3)$ & 23 & 2 & no & no\\
$G_2(4)$ & 32 & 2 & no & no\\
$G_2(5)$ & 44 & 1 & no & no\\
$G_2(7)$ & 72 & 1 & no & no\\
$F_4(2)$ & 95 & 2 & no & no\\
$F_4(3)$ & 273 & 1 & no & no\\
$E_6(2)$ & 180 & $2^*$ & no & no\\
${}^2F_4(8)$ & 113 & $3^*$ & no & no\\
${}^2E_6(2)$ & 126 & 6 & no & no\\
${}^3D_4(2)$ & 35 & 3 & real & yes\\
${}^3D_4(3)$ & 126 & -- & real & yes\\
${}^3D_4(4)$ & 345 & -- & real & yes\\
\bottomrule
\end{tabular}
\end{table}

\begingroup
\linespread{1}\selectfont

\endgroup

\end{document}